\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[hmargin=28mm,vmargin=25mm]{geometry}
\makeatletter
\renewcommand{\fps@figure}{htbp}
\renewcommand{\fps@table}{htbp}
\makeatother
\AddToHook{file/propagation.tex/after}{\par}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx,booktabs,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks,pdfauthor={Haibo Lu},
  pdftitle={A variational law for front selection under slow temporal variation}]{hyperref}
\hypersetup{pdflinkmargin=0.25pt}
\usepackage{bookmark}
\usepackage[figure]{hypcap}
\ifdefined\pdftrailerid
  \pdftrailerid{}
\fi
\ifdefined\pdfsuppressptexinfo
\fi
\ifdefined\pdfglyphtounicode
  \begingroup
  \newcommand*{\mapmathsizes}[2]{%
    \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \mapmathsizes{parenleft}{0028}\mapmathsizes{parenright}{0029}
  \mapmathsizes{bracketleft}{005B}\mapmathsizes{bracketright}{005D}
  \mapmathsizes{braceleft}{007B}\mapmathsizes{braceright}{007D}
  \mapmathsizes{radical}{221A}
  \pdfglyphtounicode{integraltext}{222B}\pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{summationtext}{2211}\pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{bracelefttp}{23A7}\pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}\pdfglyphtounicode{braceex}{23AA}
  \endgroup
\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\R}{\mathbb R}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\loc}{\mathrm{loc}}

\newcommand{\head}[1]{\par\noindent\textbf{#1}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\1}{\mathbf 1}
\newcommand{\bav}{\overline a}
\newcommand{\cE}{\mathcal E}
\newcommand{\cL}{\mathcal L}
\newcommand{\cJ}{\mathcal J}
\newcommand{\sfz}{s_{\mathrm f}}
\newcommand{\sd}{s_{\mathrm d}}
\newcommand{\Xt}{X_{\theta}^T}
\newcommand{\Hm}{H_-}
\newcommand{\Hp}{H_+}
\newcommand{\M}{\mathfrak m}
\newcommand{\lc}{\widehat}
\begin{document}
\title[Front selection under slow temporal variation]{A variational law for front selection\\ under slow temporal variation}
\author[Haibo Lu]{Haibo Lu\\\NoCaseChange{Shanghai Institute of Technology}}
\date{December 27, 2026}
\begin{abstract}
We study scalar reaction--diffusion equations on the line
with slowly varying monostable reactions. We give a criterion
for convergence of the scaled front position and a variational
formula for its limit. The formula combines motion at the least
frozen wave speed with linear propagation subject to a growth
constraint at every intermediate time.
At interior differentiability points of the limit we obtain
the instantaneous velocity and local wave profile. When linear
growth is positive somewhere, the lower and upper exponential
decay rates of the initial mass characterize convergence at all
positive slow times for fixed measurable data of positive mass,
even with disconnected support. In a noncubic family the limiting
position can leave the continued pushed wave before, at or after
the same frozen transition. For a ramped Nagumo equation we
determine exactly which initial tails keep the limiting position
on that branch throughout.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

Consider an invasion front whose speed is selected by nonlinear
growth in the interior of the front. As a parameter changes
slowly, the least traveling wave speed of the frozen equation
may fall to the linear spreading speed. Does the evolving
solution leave the pushed wave at this transition? The question
arises in the ramped Nagumo equation studied numerically by
Avery, Garcia-Lopez, Goh, Hosek and Shade
\cite[Sec.~6, (6.3), Fig.~6.3]{AGGHS},
\begin{equation}\label{eq:openN}
 u_t=u_{xx}+u(1-u)(s+u),\qquad s=t/T,\qquad x\in\R .
\end{equation}
With $q=1/\sqrt2$, the frozen pushed wave has speed $q+s/q$
for $0\le s<1/2$. Its explicit profile continues through
$s=1/2$ and beyond, where the least speed is $2\sqrt s$
\cite[Sec.~6.2, (6.9)]{AHS}. At $T=1000$ the simulations in
\cite{AGGHS} showed a later change of speed, roughly over
$0.8<s<1$, towards $3\sqrt{s/2}$. The authors asked how the
delay behaves as the ramp slows down.

We divide level positions by $T$ and take the limit at fixed
$s$. We define departure as the infimum of the slow times
at which this limit differs from the scaled position of the
continued wave. For the step
$u(0,x)=\1_{(-\infty,0]}(x)$ we prove that this time is $1$,
a delay of $1/2$ in slow time. The definition concerns the
limit as $T\to\infty$ and leaves open the behavior of
transition times detected in finite ramps.

For \eqref{eq:openN} the integral of the continued speed and
the prediction from linear growth starting at zero are, in
scaled coordinates,
\[
 C(s)=qs+s^2/(2q),\qquad L(0,s)=\sqrt2\,s^{3/2}.
\]
They satisfy $C(s)-L(0,s)=qs(1-\sqrt{s})^2$. Thus choosing
the larger position would retain $C$ forever. The step position
follows $C$ up to tangency and $L(0,s)$ afterwards. With
different initial data the position can follow $C$ forever
or leave it even before the frozen transition.
\subsection{The selection rule}
We prove a law for
$u_t=u_{xx}+f(t/T,u)$ with monostable $f$, positive between
its zeros $0$ and $1$, and $f_u(s,1)<0$. We allow
$a(s)=f_u(s,0)$ to be nonmonotone and to vanish where
$f_{uu}(s,0)>0$. Under the precise regularity conditions
in \eqref{eq:g}, we need only $a$ and the least frozen wave
speed $c_*$ to compute the position for a step. Set
$A(s)=\int_0^s a(v)\dd v$. On each interval $[r,b]$ of
a finite partition of $[0,s]$ choose either
\[
 \int_r^b c_*(v)\dd v
 \qquad\text{or}\qquad
 2\sqrt{(b-r)(A(b)-A(r))}.
\]
The second choice is allowed only when the graph of $A$
lies below or on its chord throughout $[r,b]$. This condition
accounts for saturation. A small disturbance that would already
have grown beyond order one on its way to $b$ cannot accumulate
all the predicted linear growth. Let $X(s)$ be the supremum
of the sums over the choices and partitions.

For the step, let $\Xt(t)$ be the rightmost position of a fixed
height $0<\theta<1$. If the hypotheses hold on every finite
slow time interval, Theorem~\ref{thm:selection} gives, for $s>0$,
\[
 T^{-1}\Xt(sT)\longrightarrow X(s),\qquad
 (\Xt)'(sT)\longrightarrow X'(s)
       \quad\text{if $X'(s)$ exists}.
\]
The position limit is uniform for $0<s\le S$ for each finite $S$.
The physical velocity limit holds even at times $t$ with
$t/T\to s$ if $s$ is an interior differentiability point.
Then the solution centered at half height converges locally to
the frozen wave of speed $X'(s)$. For a limiting wave $W$ we measure
decay by $\lim_{x\to\infty}(-W'/W)(x)$. The leading-edge
measurement $u_x/u$ in \cite[Fig.~6.3]{AGGHS} uses the
opposite sign and samples the solution at finite $T$.
Only upward corners can interrupt differentiability of $X$.

If $X'(s)>c_*(s)$, a linear segment from some $r<s$ attains
$X(s)$ when launched from $X(r)$. With
$\lambda=\sqrt{(A(s)-A(r))/(s-r)}>0$ we have
\[
 X(s)=X(r)+2\lambda(s-r),\qquad
 X'(s)=\lambda+\frac{a(s)}{\lambda}.
\]
If $a$ is strictly increasing and $r>0$, the front at $r$
is pushed. The same $\lambda$ is the larger root of
$\lambda^2-c_*(r)\lambda+a(r)=0$ at launch and the smaller
root of $\lambda^2-X'(s)\lambda+a(s)=0$ at arrival. We use
this relation to determine
when a front leaves a specified continuation of the pushed
wave. In a family of noncubic reactions with the same
$a(s)$ and the same frozen transition, we obtain early,
immediate and delayed departure. Even when the left and right
velocities of the limiting position agree at departure,
the front can move either faster or slower than the continued
wave for a short time afterwards.

\subsection{Dependence on the initial tail}
Theorem~\ref{thm:selection} permits $T$-dependent measurable
initial profiles with values in $[0,1]$, possibly with disconnected
support, provided their mass in a fixed bounded interval stays
bounded away from zero and their tails satisfy the conditions
below.
For an initial profile $u_0^T$ define
\[
 H_T(\ell)=-\frac1T\log\left(\sup_{w\ge T\ell}
               \int_w^{w+1}u_0^T(x)\dd x\right),\qquad \ell>0,
\]
with $-\log0=\infty$. A disturbance can begin the first
linear segment at $\ell$ by paying its cost out of the
available growth. Assume each of the pointwise lower and upper
limiting costs is either infinite on $(0,\infty)$ or continuous
there with secant slopes bounded below by a positive constant.
On a finite slow interval, convergence of the scaled position
at every positive time is equivalent to the two costs giving
the same path. Velocity and profile convergence then hold at
each interior differentiability point.

Now fix a measurable $0\le u_0\le1$ with positive mass on
some bounded interval. Suppose \eqref{eq:g} holds on every
finite slow interval and $a$ is positive somewhere. Write
$\underline k$ and $\overline k$ for the lower and upper
limits of $H_T(1)$ as $T\to\infty$.
By Theorem~\ref{thm:fixedgeneral}, the scaled position of
one fixed height has a finite limit at every $s>0$ if and
only if $\underline k>0$ and either $\underline k=\overline k$
or $\underline k\ge k_c$, with $k_c$ given by \eqref{eq:Gk}.
In \eqref{eq:openN} this threshold is infinite and the
criterion is equivalent to the existence of
\[
 k=\lim_{x\to\infty}-x^{-1}\log\int_x^\infty u_0(v)\dd v
      \in(0,\infty] .
\]
For $k<q$ the position departs at $2qk$ with a jump in
velocity. For $k>q$ it departs at $1$, and for finite
$k>q$ the speed changes again, continuously, from
$3\sqrt{s/2}$ to $k+s/k$ at $2k^2$. Global agreement with
$C$ is equivalent to $k=q$. For the families above, agreement
with $C$ for all $s>0$ is equivalent to
$H_T(\ell)\to q\ell$ for every $\ell>0$
(Corollary~\ref{cor:fixed}).

\subsection{Earlier results and method}
For nonsteady media M\'endez, Fort and Pujol \cite{MFP}
analyzed pushed fronts by singular perturbation and fronts of
KPP type, with $f(s,u)\le a(s)u$, by a Hamilton--Jacobi
calculation. The latter approach is related to the geometric
optics limit studied by Evans and Souganidis \cite{ES}.
The time-dependent reaction rate in \cite[Sec.~3.1, (34)]{MFP}
gives the prediction $2\sqrt{sA(s)}$ from a single chord.
For a step with $c_*=2\sqrt a$ throughout, we obtain the
integral in \eqref{eq:linear} involving the least concave
majorant of $A$. It can be strictly smaller, as
Figure~\ref{fig:prefix} illustrates. A corresponding expression
with cumulative variance occurs for variable-speed branching Brownian motion
\cite[(1.4)]{ABGH}.

For $u_t=\sigma(t/T)^2u_{xx}+u(1-u)$ with smooth positive
$\sigma$, $\sigma'>0$ on $[0,1]$ and nonzero smooth compactly
supported data $0\le u_0<1$, Nolen, Roquejoffre and Ryzhik
\cite[(3.2), (4.1), Theorem~4.1]{NRR} resolve a smaller scale.
At time $T$ the rightmost half-height lags behind
$2T\int_0^1\sigma(v)\dd v$ by $\nu T^{1/3}+O(\log T)$ for
a constant $\nu>0$.
Here we study leading displacements and instantaneous speeds
allowing pushed intervals interspersed with intervals of
linear selection.

Tsubota, Mahajan, van Kan and Knobloch
\cite[Sec.~IV.2, (26), (30)--(32), Figs.~11--12]{TMvK}
studied a different cubic with time-dependent linear and cubic
coefficients. They observed both early and delayed changes in
velocity and compared the integrated speeds from time zero
with crossings of prescribed velocity fractions. For a convex
power ramp, a disturbance launched at an intermediate time
gives a position strictly ahead of both the continued wave and
the linear prediction from zero on an interval after the
frozen transition. For \eqref{eq:power} this is the range
$1<s<((1+\alpha)/2)^{1/\alpha}$ for $a(s)=s^\alpha$,
$\alpha>1$.

The step laws for these two cubics
and the Nagumo law for Gaussian data or data with support
bounded on the right were
obtained in the author's earlier manuscript
\cite[Theorems~1.1, 2.1, 7.1 and 8.1]{Lu}.
Here we derive them at the level of position and limiting
velocity from a common rule for general monostable reactions.
The proofs below are independent of that manuscript.

For the autonomous reaction $f(u)=u(1-u)$, consider initial
data in $[0,1]$ tending to one on the left and zero on the
right. As recalled in \cite[(1.11)]{HN}, if for some $h>0$
the mass on $[x,(1+h)x]$ is $\exp(-kx+o(x))$ with $0<k<1$,
then the spreading speed is $k+1/k$. Hamel and Nadin also
give sufficient conditions involving heat evolution and
oscillatory examples
with distinct lower and upper speeds
\cite[Theorems~2.1 and~2.7]{HN}. Our test \eqref{eq:fixedtest}
decides whether variations in the tail affect convergence on
the entire slow time axis for a given reaction history.

For the lower bound on position we propagate a fixed amount
of local mass through the intervals of a partition. The main
difficulty in the upper bound is to limit what a pushed wave
can supply to the region
ahead of it. We truncate the wave and estimate the effect of
the cutoff at all possible times of emission. The slopes of
a concave majorant of the proposed position provide the
exponential weights in this estimate. To test convergence we
show that if the two predicted paths differ, there is a
time at which one initial point is indispensable for an
optimal displacement.

To obtain velocities, we first estimate the logarithmic
derivative ahead of the front. Comparison of slopes at equal
heights is related to the shape defect used by An, Henderson
and Ryzhik \cite[(1.21)--(1.24)]{AHR2} for autonomous fronts.
Here an integral inequality for reciprocal slopes transfers
information from exponentially small amplitudes to the
interior of the front.

\head{Organization.}
Sections~\ref{sec:law} and~\ref{sec:geom} formulate the law
and determine its one-sided velocities. We construct the
frozen waves in Section~\ref{sec:waves}, then prove the
position estimates and the criterion for convergence in
Sections~\ref{sec:pos} and~\ref{sec:costs}. The exterior
estimates of Section~\ref{sec:exterior} lead to wave and
velocity selection in Section~\ref{sec:speed}.
Sections~\ref{sec:paths} and~\ref{sec:nag} apply the law to
slow passage. Appendices~\ref{sec:noncubic} and~\ref{sec:examples}
give the noncubic construction and the finite-rate calculation.

\head{Conventions and notation.}
We write $s=t/T$ and $\xi=x/T$ for slow time and space.
Primes denote derivatives in the indicated variable, and
$z_+=\max(z,0)$. Constants in estimates may change between
occurrences. All positions refer to the right front. Numbered
references to the two ramp studies use the preprints specified
in the bibliography.

\section{The variational law}\label{sec:law}

A front can advance by following the wave of least speed
of the frozen equation. It can also be overtaken by a disturbance that has spent
a long time at very small amplitude. We first specify how to measure
the size of such a disturbance at time zero.

\subsection{The equation and its initial trace}
Throughout the paper $T$ tends to infinity. For $0<S<\infty$ let
$u=u^T$ be the bounded solution on the line of
\begin{equation}\label{eq:pde}
 \begin{gathered}
 u_t=u_{xx}+f(s,u),\qquad s=t/T\in(0,S],\\
 f(s,u)=u(1-u)g(s,u),\qquad u(0,x)=u_0^T(x).
 \end{gathered}
\end{equation}
Our hypotheses are
\begin{equation}\label{eq:g}
 \begin{gathered}
 g\in C^\zeta([0,S];C^2[0,1]),\qquad 0<\zeta\le1,\qquad
 g(s,u)>0\quad(0<u\le1),\\
 a(s)=g(s,0)\ge0,\qquad g_u(s,0)>0\quad\text{if }a(s)=0,
 \qquad A(s)=\int_0^s a(v)\dd v .
 \end{gathered}
\end{equation}
Here $\zeta=1$ means Lipschitz continuity. We allow $a$ to
decrease and even to vanish on intervals. For continuous positive
diffusivity $D(\tau/T)$ in physical time $\tau$, take
$t=\int_0^\tau D(v/T)\dd v$ and divide the physical reaction by
$D$ at the corresponding time. We require \eqref{eq:g} in this
clock. Multiplication by $D$ recovers velocities in $\tau$.

The traces are measurable and for some fixed $B,m_0>0$ satisfy
\begin{equation}\label{eq:seedmass}
 0\le u_0^T\le1,\qquad \int_{-B}^{B} u_0^T(x)\dd x\ge m_0 .
\end{equation}
We take the mild solution at time zero. Heat evolution and
comparison give uniqueness, $0\le u\le1$ and classical regularity
for $t>0$. For $0<\theta<1$ let
\[
 \Xt(t)=\sup\{x\in\R:u(t,x)\ge\theta\},
 \qquad \sup\varnothing=-\infty .
\]
A narrow peak can have height one and exponentially small mass.
We measure the initial tail by taking a supremum over unit
intervals to the right of a given point.

\begin{definition}\label{def:mass}
With $-\log0=+\infty$, put for $\ell>0$
\begin{equation}\label{eq:unitmass}
 \M_T(x)=\sup_{w\ge x}\int_w^{w+1}u_0^T(v)\dd v,\qquad
 H_T(\ell)=-T^{-1}\log \M_T(T\ell).
\end{equation}
Write $\Hm=\liminf_{T\to\infty}H_T$ and
$\Hp=\limsup_{T\to\infty}H_T$ pointwise on $(0,\infty)$.
A cost $H:[0,\infty)\to[0,\infty]$ has $H(0)=0$.
We call it regular if either $H=\infty$
on $(0,\infty)$ or $H$ is finite and continuous there and for some
$d>0$
\begin{equation}\label{eq:lowercost}
 H(v)-H(w)\ge d(v-w)\qquad (0\le w<v).
\end{equation}
We set $\Hm(0)=\Hp(0)=0$. A jump at zero is allowed.
\end{definition}

Changing the interval length to any fixed positive number leaves
the limiting costs unchanged by a finite covering. For a
nonincreasing trace, $u_0^T(x+1)\le\M_T(x)\le u_0^T(x)$.
For a fixed trace, write $\M=\M_T$. If $\underline k$ and
$\overline k$ are the lower and upper limits of
$-x^{-1}\log\M(x)$ as $x\to\infty$, then
$\Hm(\ell)=\underline k\ell$ and $\Hp(\ell)=\overline k\ell$
at every $\ell>0$. In particular, the step, fixed compactly
supported data and a fixed Gaussian have infinite cost on
the right. We denote this cost by $H_\infty$.

\subsection{Displacements over a time interval}
For fixed $s$ let $c_*(s)$ be the least speed of a decreasing wave
$W_{s,c}$ satisfying
\begin{equation}\label{eq:tw}
 W''+cW'+f(s,W)=0,\quad W(-\infty)=1,\quad
 W(+\infty)=0,\quad W(0)=1/2 .
\end{equation}
We shall prove that $c_*$ is positive and continuous, that
$c_*\ge2\sqrt a$ and that the normalized wave exists uniquely
for every $c\ge c_*$. We write $c_0=\min_{[0,S]} c_*$.
The wave of speed $c_*(s)$ is pushed if $c_*(s)>2\sqrt{a(s)}$
and linearly selected at equality.

Consider the linearization at zero with a point mass
$\exp(-Th)$ at time $Tr$. At a distance $2\lambda T(v-r)$
from its source, for fixed $v>r$, the scaled logarithm of the
solution is
\[
 A(v)-A(r)-h-\lambda^2(v-r)-\frac{\log(4\pi T(v-r))}{2T}.
\]
We require its limit as $T\to\infty$ to vanish at the end of a
linear segment and to be nonpositive at every intermediate time.

\begin{definition}\label{def:X}
Set $X[H](0)=0$. For $0<s\le S$ let $X[H](s)$ be the supremum
of the sums obtained by taking a finite partition of $[0,s]$
and applying one of the following rules on each interval $[r,b]$.
\begin{itemize}
\item A wave segment contributes $\int_r^b c_*(v)\dd v$.
\item A linear segment contributes $2\lambda(b-r)+\ell$.
Ordinarily $\ell=h=0$. On the first interval only, one may
choose $\ell>0$ and $h=H(\ell)<\infty$ instead. We require
\begin{equation}\label{eq:prefix}
 \lambda=\sqrt{\frac{A(b)-A(r)-h}{b-r}}\ \ge0,\qquad
 A(v)-A(r)-h\le\lambda^2(v-r)\qquad(r<v<b),
\end{equation}
with nonnegative radicand.
\end{itemize}
For $Y=X[H]$, a linear segment ending at $s$ is \emph{active}
if it satisfies \eqref{eq:prefix} with $b=s$ and
\begin{equation}\label{eq:active}
 Y(s)=z+2\lambda(s-r),\qquad
 z=\begin{cases}
 Y(r)&\text{for an ordinary start},\\
 \ell&\text{for an initial start}.
 \end{cases}
\end{equation}
Thus we use the supremum up to $r$, even if no finite partition
attains it. Denote the set of active $\lambda$ by $\Lambda_H(s)$.
\end{definition}
For instance, take $g(v,u)=a(v)$ on $[0,1]$, so that
$c_*=2\sqrt a$ by Lemma~\ref{lem:frozen}. In
Figure~\ref{fig:prefix} both paths have $A(1)=1$.
On the left $A(v)=(v+v^2)/2$ is convex. The chord on
$[0,1]$ gives $X[H_\infty](1)=2$, since Cauchy--Schwarz
bounds every sum by $2$. On the right $A(v)=(3v-v^2)/2$
is strictly concave. No ordinary linear segment of positive
length satisfies \eqref{eq:prefix}. Thus
\[
 X[H_\infty](1)=2\int_0^1\sqrt{3/2-v}\dd v
 =\tfrac43\big((3/2)^{3/2}-(1/2)^{3/2}\big)<2 .
\]

\begin{figure}
 \centering
 \includegraphics[width=\linewidth]{figures/prefix.pdf}
 \caption{Cumulative growth (solid) and the chord for a launch at zero
 (dashed). Only the left chord satisfies \eqref{eq:prefix}.}
 \label{fig:prefix}
\end{figure}

Figure~\ref{fig:partition} combines the two rules for a finite cost $H$.
We use \eqref{eq:prefix} with $h=H(\ell)$ for $\ell>0$ to find
$\lambda_1$ and with $h=0$ to find $\lambda_2$. The filled dots
above the time axis mark successive sums. Along a dashed segment
the disturbance can still be exponentially small. The supremum
of the terminal sums over all admissible partitions and choices
gives $X[H](s)$.

\begin{figure}
 \centering
\begingroup
\definecolor{ink}{HTML}{202833}
\definecolor{wave}{HTML}{1769A3}
\definecolor{linear}{HTML}{B04415}
\definecolor{guide}{HTML}{808994}
\begin{tikzpicture}[
 x=.96pt,y=1pt,font=\small,text=ink,
 every node/.style={inner sep=1.8pt,align=center},
 guide/.style={draw=guide,line width=.5pt},
 projection/.style={draw=guide,densely dotted,line width=.55pt},
 launch/.style={draw=linear,line width=1.4pt,dash pattern=on 5pt off 2.8pt},
 time/.style={guide,-{Stealth[length=4pt,width=4pt]}}]
 \coordinate (L) at (0,16);
 \coordinate (R) at (80,24);
 \coordinate (B) at (200,52.84996);
 \coordinate (S) at (320,91.54879);
 \draw[time] (0,0) -- (335,0) node[right] {$v$};
 \draw[time] (0,0) -- (0,88);
 \node[anchor=west] at (3,86) {Displacement};
 \draw[projection] (R) -- (80,0);
 \draw[projection] (B) -- (200,0);
 \draw[projection] (S) -- (320,0);
 \draw[launch] (L) -- (R);
 \draw[wave,line width=1.55pt] (R) .. controls
   (120,31.91960) and (160,41.53625) .. (B);
 \draw[launch] (B) -- (S);
 \draw[draw=linear,fill=white,line width=1pt] (L) circle[radius=2.4pt];
 \foreach \point in {R,B,S}{\fill[ink] (\point) circle[radius=2.25pt];}
 \node[left=3pt] at (L) {$\ell$};
 \node[anchor=south east] at (318,94) {Sum $\le X[H](s)$};
 \node[text=linear] at (42,45) {Linear, $h=H(\ell)$\\$\ell+2\lambda_1r$};
 \node[text=wave] at (137,62) {Wave\\$\int_r^b c_*(v)\dd v$};
 \node[text=linear] at (260,36) {Linear, $h=0$\\$2\lambda_2(s-b)$};
 \foreach \x/\t in {0/0,80/r,200/b,320/s}{
   \draw[guide] (\x,0) -- (\x,-3);
   \node at (\x,-10) {$\t$};
 }
 \fill[linear!11] (0,-27) -- (0,-42) .. controls
   (26.66667,-50.33333) and (53.33333,-45.33333) .. (80,-27) -- cycle;
 \fill[linear!11] (200,-27) .. controls
   (240,-57) and (280,-57) .. (320,-27) -- cycle;
 \draw[guide] (0,-27) -- (80,-27) (200,-27) -- (320,-27);
 \draw[guide] (0,-27) -- (0,-42);
 \draw[linear,line width=1.05pt] (0,-42) .. controls
   (26.66667,-50.33333) and (53.33333,-45.33333) .. (80,-27)
   (200,-27) .. controls (240,-57) and (280,-57) .. (320,-27);
 \foreach \x/\y in {0/-42,80/-27,200/-27,320/-27}{
   \fill[linear] (\x,\y) circle[radius=1.8pt];
 }
 \node[left=2pt] at (0,-27) {$0$};
 \node[left=2pt] at (0,-42) {$-h$};
 \node[right=2pt] at (320,-27) {$0$};
 \node at (140,-37) {Growth constraint\\\eqref{eq:prefix}};
 \node at (40,-60) {$A(v)-H(\ell)-\lambda_1^2 v$};
 \node at (260,-60) {$A(v)-A(b)-\lambda_2^2(v-b)$};
\end{tikzpicture}
\endgroup\par

 \caption{A mixed partition (schematic). Both lower curves
 stay nonpositive and reach zero at arrival.}
 \label{fig:partition}
\end{figure}

\subsection{Selection and convergence}
Reducing the cost can only increase the predicted displacement
or leave it unchanged, as we show in \eqref{eq:startcompact}.
For families with possibly oscillating tails put
\[
 X=X[\Hm],\qquad Z=X[\Hp].
\]
We compare the entire functions, since the time at which a
particular part of the initial tail matters can be short.

\begin{theorem}\label{thm:selection}
Assume \eqref{eq:g}, \eqref{eq:seedmass} and regularity of both
$\Hm,\Hp$ in Definition~\ref{def:mass}.
Then $Z\le X$. For every $s\in(0,S]$ and every $0<\theta<1$,
\begin{equation}\label{eq:limits}
 Z(s)\le\liminf_{T\to\infty}\frac{\Xt(sT)}{T}
 \le\limsup_{T\to\infty}\frac{\Xt(sT)}{T}=X(s).
\end{equation}
Finite limits at every such $s$ for one fixed $\theta$ exist
if and only if $Z=X$ on $[0,S]$. In this case, for each compact
interval $\Theta\subset(0,1)$ and some $t_0=t_0(\Theta)>0$,
\begin{equation}\label{eq:position}
 \sup_{\theta\in \Theta,\,t_0\le t\le ST}
 \left|\frac{\Xt(t)}T-X(t/T)\right|\longrightarrow0 .
\end{equation}
For nonincreasing traces tending to one uniformly as
$x\to-\infty$, the range can be extended to $0<t\le ST$.

For any regular cost $H$, $Y=X[H]$ is Lipschitz.
All active exponents are positive. On $(0,S)$ the function
\begin{equation}\label{eq:defV}
 V_H(s)=\max\left(\{c_*(s)\}\cup
 \{\lambda+a(s)/\lambda:\lambda\in\Lambda_H(s)\}\right)
\end{equation}
is well defined, right continuous and has left limits, with
$Y'_-(s)=V_H(s-)\le V_H(s)=Y'_+(s)$.
Thus $Y$ is differentiable except for at most countably many
upward corners.

If $Z=X$ and $X$ is differentiable at $s\in(0,S)$, then along
every sequence $T\to\infty$, $t/T\to s$, for each compact
interval $\Theta\subset(0,1)$,
\begin{equation}\label{eq:vel}
 \begin{split}
 \sup_{\theta\in \Theta}\left|(\Xt)'(t)-X'(s)\right|&\longrightarrow0,\\
 u(t,X_{1/2}^T(t)+\,\cdot\,)&\longrightarrow W_{s,X'(s)}
                              \quad\text{in }C^2_{\loc}(\R).
 \end{split}
\end{equation}
The rightmost levels in \eqref{eq:vel} are differentiable for
all sufficiently large $T$ along the sequence.
\end{theorem}

In \eqref{eq:limits} only the upper limit is identified in
general. A low cost at a single well-chosen initial point can
produce a large displacement along a subsequence. A high cost
at that point alone need not limit the contribution from other
points. When $X\ne Z$, Lemma~\ref{lem:exposed} isolates a
time at which one point is indispensable.

In \eqref{eq:vel}, $(\Xt)'$ is the derivative in physical
time $t$ and $X'$ the derivative in slow time $s$.
Even when $X'(s)>c_*(s)$, the selected wave is a frozen wave.
The speed of the line in \eqref{eq:active} is $2\lambda$,
whereas the speed of its point of arrival in \eqref{eq:defV} is
$\lambda+a(s)/\lambda$. The distinction will allow us to
identify the time at which a disturbance left the front.

Figure~\ref{fig:roadmap} shows where the proof of \eqref{eq:vel}
goes beyond \eqref{eq:position}. To control the instantaneous
velocity we estimate $-u_x/u$ ahead of the front and compare
reciprocal slopes at equal heights.

\begin{figure}
 \centering
\begingroup
\definecolor{ink}{HTML}{202833}
\definecolor{main}{HTML}{1769A3}
\definecolor{other}{HTML}{B04415}
\definecolor{rule}{HTML}{647481}
\newcommand{\partlink}[2]{\hyperref[#1]{\textbf{\S\ref*{#1}\enspace #2}}}
\begin{tikzpicture}[
 x=1pt,y=1pt,font=\small,text=ink,
 every node/.style={align=center,inner sep=2pt},
 flow/.style={draw=rule,line width=.75pt,-{Stealth[length=5pt,width=5pt]}},
 use/.style={flow,draw=main},
 tag/.style={fill=white,inner sep=2.5pt}]
 \node (geo) at (82,0) {\partlink{sec:geom}{Supporting lines}\\
   One-sided velocities \eqref{eq:defV}};
 \node (waves) at (241,0) {\partlink{sec:waves}{Frozen waves}\\
   Slopes at equal heights \eqref{eq:stepup}};
 \node (bounds) at (161,-46) {\partlink{sec:pos}{Local mass and wave cutoffs}\\
   Position bounds \eqref{eq:limits}};
 \draw[flow] (geo.south) -- (120,-31);
 \draw[flow] (waves.south) -- (202,-31);
 \node (loss) at (74,-110) {\partlink{sec:costs}{One indispensable start}\\
   No position limit at some $s$};
 \node (pos) at (244,-110) {\partlink{sec:pos}{Position} \eqref{eq:position}\\
   Filling behind the front \eqref{eq:fill}};
 \draw[flow,draw=other] (123,-60) -- (74,-76) -- (loss.north);
 \draw[use] (199,-60) -- (244,-76) -- (pos.north);
 \node[tag,text=other] at (74,-76) {$Z<X$ somewhere};
 \node[tag,text=main] at (244,-76) {$Z=X$ on $[0,S]$};
 \node (edge) at (244,-152) {\partlink{sec:exterior}{Exterior decay}\\
   Bounds on $-u_x/u$};
 \draw[use] (pos.south) -- (edge.north);
 \node (slope) at (244,-194) {\partlink{sec:speed}{Local inversion}\\
   Comparison of reciprocal slopes};
 \draw[use] (edge.south) -- (slope.north);
 \draw[flow,rounded corners=4pt] (waves.east) -- (333,0)
    -- (333,-194) -- (slope.east);
 \node (point) at (89,-194) {$0<s<S$\\$X'(s)$ exists};
 \draw[use] (point.east) -- (slope.west);
 \node[text=main] (velocity) at (244,-230)
   {\textbf{Velocity and profile} \eqref{eq:vel}};
 \draw[use] (slope.south) -- (velocity.north);
\end{tikzpicture}
\endgroup\par

 \caption{Main dependencies in the proof of
 Theorem~\ref{thm:selection}.}
 \label{fig:roadmap}
\end{figure}

\section{Geometry of the limiting position}\label{sec:geom}

In this section we take $a,c_*$ continuous,
$c_*\ge2\sqrt a\ge0$ and $c_0>0$, and work with
$Y=X[H]$. We first allow a lower semicontinuous nondecreasing
cost, with $H(\ell)\ge d\ell$ for some $d>0$. Such costs
will occur on subsequences even when both limiting costs are
regular. We impose regularity when proving the velocity formula.

\subsection{Displacement at a prescribed initial cost}
A subinterval of an admissible segment need not be admissible.
To cut a segment, we must replace its chord by several chords
and possibly some intervals of wave propagation.

Write $\lc B$ for the least concave majorant of $B$ on $[r,s]$.
We use functions Lipschitz in the interior whose endpoint
values are at least their respective one-sided limits.
The majorant agrees with $B$ at the endpoints. Its graph is the
upper boundary of the convex hull of the closed hypograph and is
affine on each component of $\{\lc B>B\}$. On the contact set
$\lc B'=B'$ almost everywhere, by differentiation at density
points. For $r<s$ the endpoint slopes are
\begin{equation}\label{eq:endpoints}
 (\lc B)'_+(r)=\sup_{r<v\le s}\frac{B(v)-B(r)}{v-r},
 \qquad
 (\lc B)'_-(s)=\inf_{r\le v<s}\frac{B(s)-B(v)}{s-v}.
\end{equation}
Indeed the lines of these slopes through the respective endpoints
majorize $B$, while concavity gives the opposite bounds.
The majorants below have bounded slopes. If $B(s)=\max B$,
these slopes are nonnegative.

For $0\le h\le A(s)-A(r)$ take
\begin{equation}\label{eq:effective}
 B(v)=\begin{cases}
 0,&v=r,\\
 A(v)-A(r)-h,&r<v\le s,
 \end{cases}\qquad
 \cE(r,s;h)=2\int_r^s\sqrt{\lc B'(v)}\dd v .
\end{equation}
Use $\cE(r,r;0)=0$. All slopes in \eqref{eq:effective} are
between zero and $\max a$. With $(r,z,h)=(r,Y(r),0)$ or
$(0,\ell,H(\ell))$ as in Definition~\ref{def:X}, we have
\begin{equation}\label{eq:Ed}
 Y(s)\ge z+\cE(r,s;h).
\end{equation}
Indeed, each open interval off the contact set gives an admissible
linear segment. For $h>0$ the first such interval starts at zero
and pays the initial cost. On the contact set,
$c_*\ge2\sqrt{\lc B'}$ almost everywhere. Using finitely many
of the open intervals, including the first when $h>0$, and
waves on the remaining gaps proves \eqref{eq:Ed} on passage to
the limit. An ordinary start uses partitions approaching $Y(r)$.

The cost affects only the largest slopes. Write $w_{r,s}$ for the
derivative of the least concave majorant of $A$ on $[r,s]$.
The next formula will also be useful for fixed exponential tails.

\begin{lemma}\label{lem:cap}
For $r<s$, let $m(h)=\sup_{r<v\le s}(A(v)-A(r)-h)/(v-r)$.
In \eqref{eq:effective},
\begin{equation}\label{eq:cap}
 \lc B'=\min(w_{r,s},m(h)),\qquad
 \int_r^s(w_{r,s}-\lc B')\dd v=h.
\end{equation}
The displacement $\cE$ is jointly continuous on its domain
and strictly decreasing in $h$ for fixed $r,s$ with $A(s)>A(r)$.
\end{lemma}

\begin{proof}
For $h>0$, some $b>r$ attains the supremum. The line
$A(r)+h+m(h)(v-r)$ majorizes $A$ and touches it at $b$.
It therefore has the same properties for $\lc A$.
The graph of $\lc B$ consists of $m(h)(v-r)$ up to $b$ and
$\lc A(v)-A(r)-h$ thereafter. This function is concave and
majorizes $B$. Conversely every concave majorant dominates the
first chord and, after addition of $A(r)+h$, majorizes $A$.
This proves the slope formula, immediate also for $h=0$.
Integration gives the second identity. As $h$ increases, the
slopes decrease on a set of positive measure and increase
nowhere. For continuity, rescale to $[0,1]$ when $r<s$.
Uniform convergence of the functions, including the common
value at zero, implies uniform convergence of the majorants.
Their derivatives converge almost everywhere by concavity,
and are uniformly bounded. On the diagonal use
$\cE\le2(s-r)\sqrt{\max a}$.
\end{proof}

For $r<s$ define $D(r,s)$ by taking the supremum of the
\emph{sum} of the displacements over all finite partitions
of $[r,s]$ as in Definition~\ref{def:X}. Each interval can
carry either a wave or an ordinary linear segment. These
choices can be mixed, and no initial payment is allowed.
Set $D(s,s)=0$. Isolating the possible use of the initial
tail gives
\begin{equation}\label{eq:startcompact}
 Y(s)=\sup_{\substack{0\le r\le s,\ \ell\ge0\\ H(\ell)\le A(r)}}
 \{\ell+\cE(0,r;H(\ell))+D(r,s)\}.
\end{equation}
An admissible first linear segment has affine majorant and
thus gives exactly its indicated displacement. The reverse
inequality follows from \eqref{eq:Ed} and concatenation.
The choice $r=\ell=0$ includes the step value $D(0,s)$.
If we reduce the cost, every feasible pair remains feasible
and its value cannot decrease by Lemma~\ref{lem:cap}. Thus
$Z\le X$ in Theorem~\ref{thm:selection}.

For a step with $c_*=2\sqrt a$ throughout, the formula simplifies to
\begin{equation}\label{eq:linear}
 D(0,s)=2\int_0^s\sqrt{w_{0,s}(v)}\dd v .
\end{equation}
To prove the upper bound take $p=1/\sqrt{w_{0,s}}$, bounded and
nondecreasing since $\min a>0$ in this case. On an ordinary
linear interval $[r,b]$,
\[
 \int_r^b p(a-\lambda^2)\dd v
 =-\int_r^b [A(v)-A(r)-\lambda^2(v-r)]\dd p(v)\ge0 .
\]
Thus both kinds of displacement are bounded by the integral
of $p^{-1}+pa$, using $p^{-1}+p\lambda^2\ge2\lambda$.
The measure $\dd p$ is supported on contacts of $\lc A$ with
$A$, so $\int_0^s p(a-w_{0,s})=0$ by the same integration by
parts. The lower bound is \eqref{eq:Ed}.
\subsection{Truncation and supporting lines}
From now on in this section take $H$ regular. We will need
uniform control of the cost of cutting even where $a$ vanishes.

\begin{lemma}\label{lem:trim}
The suprema over partitions defining $Y$ and $D$ are unchanged
if we retain all wave segments and restrict only the linear
segments as follows. For ordinary starts require
$\lambda\ge c_0/2$. For paid initial starts require $\lambda\ge d$
with $d$ as in \eqref{eq:lowercost}. All active linear segments
satisfy these bounds. The functions $Y$ and $D$ are Lipschitz, and
$Y(s)-Y(r)\ge c_0(s-r)$. The supremum in \eqref{eq:startcompact}
is attained and $H(Y(s))>A(s)$ for $s>0$.
\end{lemma}

\begin{proof}
We first improve slow segments, then cut the remaining ones.

\head{Step 1. Lower bounds on $\lambda$.}
A wave improves any ordinary segment with $\lambda<c_0/2$.
For an initial segment ending at $s$ with $\lambda<d$ we have
$m(h)=\lambda^2$ in Lemma~\ref{lem:cap}. Decrease $h$ to
$h'\ge0$ until $m(h')=d^2$, stopping at zero if $m(0)\le d^2$.
The function $m$ is continuous for $h>0$ by compactness away
from the starting point, and $m(h)\uparrow m(0)$ as $h\downarrow0$.
If $h'>H(0+)$ write $h'=H(\ell')$. Otherwise set $\ell'=0$.
In either case $h-h'\ge d(\ell-\ell')$, using
$H(\ell)-H(0+)\ge d\ell$ in the second case.

The new slopes $w$ in \eqref{eq:cap} lie between $\lambda^2$
and $d^2$. Therefore
\[
 \cE(0,s;h')-2s\lambda
 =2\int_0^s\frac{w-\lambda^2}{\sqrt w+\lambda}\dd v
 >\frac{h-h'}d\ge\ell-\ell' ,
\]
where $0/0$ contributes zero. If $\ell'=0$ we may reduce
the cost further to zero. If $\ell'>0$ the first new exponent
is $d$. The finite approximations in \eqref{eq:Ed}, followed
by replacement of slow ordinary segments, give the claimed
strict improvement.

\head{Step 2. A cut at $u$.}
Consider a linear segment satisfying Step~1 on $[r,b]$
with $r<u<b$.
If $A(u)-A(r)\ge h$, the slopes $w$ for \eqref{eq:effective}
on $[r,u]$ satisfy $0\le w\le\lambda^2$ by \eqref{eq:prefix}.
The loss on cutting the segment is at most
\begin{align}
 2\lambda(b-r)-\cE(r,u;h)
 &=2\lambda(b-u)+
       2\int_r^u\frac{\lambda^2-w}{\lambda+\sqrt w}\dd v,
 \label{eq:cut}\\
 \int_r^u(\lambda^2-w)\dd v&=\int_u^b(a-\lambda^2)\dd v .
 \label{eq:budget}
\end{align}
This is $O(b-u)$ by Step~1. Otherwise the segment is initial,
$\lambda^2 b\le\int_u^b a$, and $\ell\le A(b)/d$, so its
entire value is $O(b-u)$. All segments to the right have
value bounded by a constant times their length, including
an initial segment when $u=0$. A wave may simply be cut.
Taking suprema and appending waves give the two bounds on
increments of $Y$.

The estimate for the terminal argument of $D$ is uniform
in the start. Appending partitions also gives
$D(r,s)\ge D(r,u)+D(u,s)$ and $Y(s)\ge Y(u)+D(u,s)$.
Deleting the beginning of an ordinary linear
segment costs at most $2\lambda$ per unit time removed.
Indeed every suffix average of $a$ is at least $\lambda^2$,
so on the retained interval all slopes in \eqref{eq:effective}
are at least $\lambda^2$. This proves Lipschitz continuity
in the other argument as well. Now \eqref{eq:startcompact}
has a compact feasible set and an upper semicontinuous
objective by Lemma~\ref{lem:cap}. Finally, if $H(Y(s))\le A(s)$,
take $\ell=Y(s)>0$ and $r=s$ there. Strict inequality would
give positive additional displacement. Equality would yield
an active initial segment with $\lambda=0$, excluded in Step~1.
\end{proof}

Two consequences compare the graph of $Y$ with straight lines.
For every active linear segment,
\begin{equation}\label{eq:support}
 Y(v)\le z+2\lambda(v-r)\quad(r\le v\le s),
 \qquad \lambda^2\le a(s).
\end{equation}
In fact the suffix argument in Lemma~\ref{lem:trim} gives
$Y(s)\ge Y(v)+2\lambda(s-v)$, and we let the suffix length
tend to zero in the average of $a$. Conversely, for either
kind of start and $k\ge0$, if $z+2k(v-r)\ge Y(v)$ on
$[r,s]$, then
\begin{equation}\label{eq:line}
 A(v)-A(r)-h\le k^2(v-r)\qquad(r\le v\le s).
\end{equation}
Otherwise a maximizing prefix of average greater than $k^2$
would give an admissible segment overtaking the line. If the
supremum is approached only as $v\downarrow r$, then $h=0$
and $a(r)>k^2$. A short wave overtakes the line in that case.
\subsection{Velocity at the end of a segment}
We now compute the one-sided velocities. The main point is to
control a change of the maximizing start when the observation
time changes. There may be infinitely many such changes.

\begin{proposition}\label{prop:reg}
The maximum in \eqref{eq:defV} exists. On $(0,S)$ the function
$V_H$ is right continuous with left limits, and
$Y'_-(s)=V_H(s-)\le V_H(s)=Y'_+(s)$.
At an interior differentiability point $s$ of $Y$,
\begin{equation}\label{eq:strictdiff}
 \lim_{u<v,\,u,v\to s}\frac{Y(v)-Y(u)}{v-u}=Y'(s).
\end{equation}
Every active exponent there solves
$\lambda+a(s)/\lambda=Y'(s)$ and is at most $\sqrt{a(s)}$.
\end{proposition}

\begin{proof}
We write $V=V_H$. We first bound secants by cutting a
nearly optimal partition. Extension of a fast segment will
then give both a right derivative and persistence of its
lower bound for nearby times.

\head{Step 1. Compactness of arrivals.}
Consider restricted linear segments ending at $b\to s>0$
with $Y(b)-z-2\lambda(b-r)\to0$, where $z$ is as in
\eqref{eq:active}. All starts and costs are bounded.
A limit of positive duration is active. The only issue
is a limit of initial costs $h$ larger than $H(\ell)$
at the limiting point, possibly zero. By \eqref{eq:prefix}
the limiting displacement from that point is $\cE(0,s;h)$.
Replacing $h$ by $H(\ell)$ strictly increases it by
Lemma~\ref{lem:cap}, contradicting \eqref{eq:startcompact}.
For vanishing duration the segments are ordinary,
$\lambda^2\to a(s)$ and $\lambda\ge c_0/2$. The limiting
arrival speed is then $2\sqrt{a(s)}\le c_*(s)$.
These facts prove attainment in \eqref{eq:defV} and upper
semicontinuity of $V$.

\head{Step 2. Upper bounds on secants.}
Take $u<v$ tending to $s>0$. Choose a restricted partition
for $v$ as in Lemma~\ref{lem:trim} with error $o(v-u)$. Let $[r,b]$ be the interval
with $r\le u<b$. All later intervals have displacement per
unit time at most $c_*(s)+o(1)$ by continuity and their short
length. This bound also applies to $[u,b]$ for a wave.

If $[r,b]$ is linear, the deficit in Step~1 is at most
the partition error, by replacement of the prefix through
$b$. Pass to a convergent subsequence. For a positive
limiting duration we eventually have $A(u)-A(r)\ge h$,
since $A(b)-A(r)-h=\lambda^2(b-r)$ stays positive and
bounded away from zero. For a vanishing duration $h=0$.
For $r<u$, the slopes $w$ in \eqref{eq:cut} are uniformly $\lambda^2+o(1)$. The upper bound follows
from the prefix condition. For the lower bound, take the
infimum of the suffix slopes. Suffixes of positive limiting
length satisfy the bound by \eqref{eq:prefix}, including
the full interval with its cost. Shorter suffixes have
average tending to $a(s)\ge\lim\lambda^2$.
Consequently \eqref{eq:cut} and \eqref{eq:budget} give
\begin{equation}\label{eq:cut1}
 Y(b)-Y(u)\le
 \big(\lambda+a(s)/\lambda+o(1)\big)(b-u)
 +\text{partition error}.
\end{equation}
When $r=u$ the estimate follows from $h=0$ and continuity
of $a$. By Step~1 the upper limit of the secants is at most
$V(s)$.

\head{Step 3. Right extension.}
If $V(u)>c_*(u)$, a maximizing arrival has $\lambda^2<a(u)$
by \eqref{eq:support}. Thus its average
$(A(v)-A(r)-h)/(v-r)$ increases just to the right of $u$.
All prefix inequalities persist, and the derivative of the
extended displacement at $u$ is $\lambda+a(u)/\lambda$.
If $V(u)=c_*(u)$ we append a wave. Together with Step~2
this proves $Y'_+(u)=V(u)$. Moreover, locally in $(0,S)$, for any fixed
$\delta>0$ the estimate
\begin{equation}\label{eq:extension}
 Y(v)-Y(u)\ge (V(u)-o(1))(v-u)\qquad(v\downarrow u)
\end{equation}
is uniform for $V(u)\ge c_*(u)+\delta$. Indeed the duration
and $a(u)-\lambda^2$ are bounded below by positive constants
by Step~1. The derivative of the extended displacement thus
has a common modulus of continuity.

\head{Step 4. One-sided continuity.}
We claim that $\liminf(V(v)-V(u))\ge0$ for $u<v$ tending
to any common interior point $s$. It suffices to consider
$V(u)\ge c_*(u)+\delta$. Fix a small number $\alpha>0$,
less than $\delta/4$. For all sufficiently close pairs,
every partition as in Step~2 of error at most $(v-u)^2$
has a linear crossing interval $[r,b]$ of duration bounded
away from zero, with
\[
 \lambda+a(b)/\lambda\ge V(u)-\alpha .
\]
Indeed otherwise a sequence of such partitions contradicts
\eqref{eq:extension} by Step~2, since waves, short segments
and all later increments have speed at most $c_*(s)+o(1)$
in the secant estimate. In particular $a(b)-\lambda^2$
is bounded away from zero. We can extend the crossing
segment from $b$ to $v$ at arrival speed at least $V(u)-2\alpha$
throughout, by the argument of Step~3. This exceeds the
displacement per unit time of every later segment. For each
fixed pair let the partition error go to zero. The extended
segments have deficits tending to zero at $v$, so by Step~1
$V(v)\ge V(u)-2\alpha$. Letting $\alpha\downarrow0$ proves
the claim.

Upper semicontinuity now gives right continuity. Distinct left
upper and lower limits would give arbitrarily close ordered
pairs with a fixed downward difference. Thus $V(s-)$ exists
and is at most $V(s)$. Jumps of size at least any fixed
positive number are locally finite by these one-sided limits.
Since $Y$ is Lipschitz with derivative $V$ almost everywhere,
integration gives the left derivative and \eqref{eq:strictdiff}.

Finally cut any fixed active segment at $u\uparrow s$.
The calculation of \eqref{eq:cut1} has zero deficit here,
so $Y'_-(s)\le\lambda+a(s)/\lambda\le V(s)$.
At differentiability both bounds agree, and \eqref{eq:support}
gives the asserted root.
\end{proof}

\section{Frozen waves and comparison at equal heights}\label{sec:waves}

We now connect the two functions $a,c_*$ in the partition
rule to \eqref{eq:pde}. We construct the least wave by evolution
from a step. The same comparison that identifies this wave will
give one of the bounds for the velocity of a front with rough
initial data.

\subsection{The spatial derivative at a level}
On any decreasing part of the solution with $u_x<0$ use
\[
 U(y)=\frac{1}{1+\e^y},\qquad J=U(1-U),\qquad E=1-2U .
\]
Define $x(t,y)$ there by $u(t,x(t,y))=U(y)$ and set
\[
 p(t,y)=\frac1{x_y(t,y)}
        =\frac{-u_x(t,x(t,y))}{J(y)} .
\]
We evaluate $g,g_u$ at $(t/T,U(y))$ unless specified otherwise.
Here $U'=-J$ and $E'=2J$. Since $u_{xx}=J(Ep^2-pp_y)$
and $p_t=-p^2(x_t)_y$,
\begin{align}
 x_t&=-p_y+Ep+g/p, \label{eq:x}\\
 p_t&=p^2p_{yy}+(g-Ep^2)p_y+p(g_u-2p^2)J. \label{eq:p}
\end{align}
Spatial differentiation and inversion at positive times are
justified by interior parabolic regularity in \eqref{eq:g}.
We will use bounds independent of the initial trace.

\begin{lemma}\label{lem:p}
At $t\ge1$, for $v=u$ or $1-u$ with $0<v<1$,
\begin{equation}\label{eq:grad}
 |v_x|\le C v\sqrt{1+|\log v|},\qquad
 |p(t,y)|\le C\sqrt{1+|y|}\quad\text{where defined}.
\end{equation}
The solution from $\1_{(-\infty,0]}$ has $p\ge m>0$ at all
heights for $t>0$. Its slope $-u_x$ at a given height dominates
that of any other solution with initial values in $[0,1]$
at every occurrence of that height at the same time.
The estimates include any frozen equation.
\end{lemma}

\begin{proof}
We prove the gradient bound first. We then compare slopes with
a fixed function of height and with the solution from a step.

\head{Step 1. Heat estimates.}
Write $G_h(x)=(4\pi h)^{-1/2}\exp(-x^2/(4h))$.
For $0\le V\le1$, $0<b\le1$ and $G_h*V(x)\le b$,
\begin{equation}\label{eq:heatgrad}
 |G'_h|*V(x)\le C h^{-1/2} b\sqrt{1+|\log b|}.
\end{equation}
Split the integral at distance $2\sqrt{h(1+|\log b|)}$
and integrate the outer Gaussian derivative. Since
$|v_t-v_{xx}|\le C v$, comparison gives
$G_h*v(t-h)\le\e^{Ch}v(t)$ for $0<h\le t$. Differentiating
the heat formula over one time unit and using \eqref{eq:heatgrad}
with $b=\min(1,\e^{Ch}v(t,x))$ gives \eqref{eq:grad}, since
$h^{-1/2}$ is integrable. For $p$ take the smaller of $u$ and
$1-u$.
\head{Step 2. A positive lower bound for the step.}
By comparison with translates and the strong maximum principle
the step evolves into a strictly decreasing profile with $u_x<0$
and end states $1,0$. For $F$ smooth and positive on $(0,1)$,
the difference $w=-u_x-F(u)$ satisfies
\begin{equation}\label{eq:defect}
 w_t-w_{xx}=[f_u+F''(w+2F)]w+
              F^2\big[(f/F)_u+F''\big].
\end{equation}
Take $F=\delta F_0$ where $F_0(u)=u(1-u)\e^{-Lu}$.
By compactness and the condition at $a=0$ in \eqref{eq:g}
we can choose $L>0$ with $\min(g_u+Lg)>0$.
Then $(f/F_0)_u=\e^{Lu}(g_u+Lg)$, so the last term of
\eqref{eq:defect} is nonnegative for small fixed $\delta>0$.
The coefficient of $w$ is $O(1+t^{-1/2})$ near zero by the heat
formula. For $\tau>0$, comparison therefore gives
$w_-(t)\le C_t G_{t-\tau}*w_-(\tau)$ with $C_t$ independent of
$\tau<t$. Since $w_-(\tau)\le F(u(\tau))\to0$ almost everywhere
as $\tau\downarrow0$, we have $p\ge\delta\e^{-L}$.

\head{Step 3. Comparison at equal height.}
Translate the two solutions so that they agree at an observation
point. Their difference, step solution first, solves a linear
heat equation with bounded potential. Evolve the positive and
negative parts of the initial difference separately with this
potential, obtaining $v_+$ and $v_-$. Initially the positive
support is to the left of the negative one. Thus
\[
 v_+(t,x_1)v_-(t,x_2)-v_+(t,x_2)v_-(t,x_1)\ge0
 \qquad(x_1<x_2).
\]
Indeed this determinant solves the heat equation in the
half-plane with potential the sum of the two potentials.
It vanishes on the diagonal and has nonnegative initial data.
At equality of the solutions, $v_+=v_-$ there. If both are
positive, taking the derivative in $x_2$ at the diagonal gives
$(v_+-v_-)_x\le0$. Otherwise both vanish identically by positivity
of heat evolution.
\end{proof}

We record the compactness used below. On an inverse branch
with $p\ge m>0$, $|y|\le K$ and $t\ge2$, one has
\begin{equation}\label{eq:invertbound}
 x_t=\frac{u_{xx}+f}{-u_x},\qquad
 p_y=Ep-\frac{u_{xx}}{pJ},\qquad
 |x_t|+|p_y|\le C(K,m).
\end{equation}
Indeed $-u_x=pJ\ge m\min_{[-K,K]}J$.
Interior parabolic estimates on backward cylinders give common
local H\"older bounds for $u_x,u_{xx}$ by \eqref{eq:g} and
$0\le u\le1$. Since $x_y=1/p$ and $x_t$ are bounded,
$p=-u_x/J$ and $p_y$ are locally equicontinuous in $(t,y)$.
Thus time translates of $p$ and $p_y$ are locally precompact
on any common strip of this kind.

\subsection{The least speed and the two spatial roots}
For a frozen wave the inverse height moves at constant speed.
Write $P(y)=1/x_y=-W'(x(t,y)-ct)/J(y)$ for the normalized
slope of $W(x-ct)$. By \eqref{eq:x},
\begin{equation}\label{eq:ode}
 P'=EP+g(s,U)/P-c .
\end{equation}
Conversely, a bounded positive solution on $\R$ gives a wave
by inverting $z=\int_0^y P^{-1}$ and setting $W(z)=U(y)$.
For $c\ge2\sqrt{a(s)}$ write
\[
 \nu_\pm(s,c)=\tfrac12\big(c\pm\sqrt{c^2-4a(s)}\big).
\]

\begin{lemma}\label{lem:frozen}
There is a positive continuous speed $c_*(s)\ge2\sqrt{a(s)}$
such that \eqref{eq:tw} has a decreasing solution precisely for
$c\ge c_*(s)$. This solution is unique. The slopes
$P(s,c,\cdot)$ depend continuously on $(s,c)$ in $C^1_{\loc}$
and decrease strictly with $c$ at each height. They have limits
\begin{equation}\label{eq:proots}
 \begin{aligned}
 P(-\infty)&=\tfrac12\big(\sqrt{c^2+4g(s,1)}-c\big),\\
 P(+\infty)&=
 \begin{cases}
 \beta_*(s):=\nu_+(s,c_*),&c=c_*(s),\\
 \nu_-(s,c),&c>c_*(s).
 \end{cases}
 \end{aligned}
\end{equation}
For $a(s)>0$ and $c>c_*(s)$ the convergence at both ends,
including that of $P'$ to zero, is exponential.
The least wave has $P_*(s,y):=P(s,c_*(s),y)\ge m>0$
uniformly. For any initial traces in $[0,1]$ and $t/T\to s>0$
as $T\to\infty$,
\begin{equation}\label{eq:stepup}
 -u_x(t,x)/J(y)\le P_*(s,y)+o(1)\qquad
 \text{where }u(t,x)=U(y)
\end{equation}
uniformly for $y$ in compact intervals.
\end{lemma}

\begin{proof}
We construct the least wave first and use it to solve the
slope equation at other speeds.

\head{Step 1. The autonomous step.}
Freeze at $s$. Comparing the step solution after any positive
time with a new step by Lemma~\ref{lem:p} shows that its slope
at fixed height is nonincreasing in time. By \eqref{eq:invertbound}
and the ensuing compactness, it converges locally in $C^1$
in $y$ to some $P_*\ge m$. Every sequence of late time
translates gives this stationary limit. Passing to the
limit in $(1/p)_t=(x_t)_y$ in distributions and using
\eqref{eq:x} gives \eqref{eq:ode} with some constant $c_*$,
uniformly bounded by the estimate on $x_t$ in
\eqref{eq:invertbound} at $y=0$.

Every decreasing wave has strictly negative derivative at
interior heights by its equation, and slope at most $P_*$
by comparison with the step. All these slopes, including
$P_*$, are bounded. In fact at large $P$ far to the right,
\eqref{eq:ode} implies $P'\ge P/4$ and hence exponential growth,
contrary to \eqref{eq:grad}. Far to the left the same argument
backwards uses $P'\le-P/4$. Very small positive slopes far
left would reach zero in finite backward distance since
$g(s,1)>0$. The only possible left limit is the first root
in \eqref{eq:proots}. To see existence, on any compact positive
interval avoiding the zeros of the limiting right hand side of
\eqref{eq:ode}, $P'$ eventually has fixed sign and is bounded
away from zero. A repeated crossing or a limit inside that
interval is impossible. Since the left root decreases with
$c$, comparison with $P_*$ gives $c\ge c_*$. The same argument
at the right end for $P_*\ge m$ gives a positive root of
$P+a/P=c_*$. In particular $c_*>0$ and $c_*\ge2\sqrt a$.
\head{Step 2. Other speeds.}
Whenever a bounded positive $Q$ satisfies
$Q'\ge EQ+g/Q-c$, solve \eqref{eq:ode} from $P(-N)=Q(-N)$.
The trajectory stays below $Q$ and away from zero locally since
$P'\ge1$ at sufficiently small $P$ on each bounded interval.
This gives local lower bounds independent of $N$ a unit distance
after entry into a slightly larger interval. Compactness as
$N\to\infty$ gives a wave. In particular take $Q=P_*$ for
$c>c_*$. For $g=a>0$, $Q=\sqrt a$ works at $2\sqrt a$, as
used in Figure~\ref{fig:prefix}. Two bounded positive solutions for
the same speed satisfy
\[
 (P_1-P_2)'=\left(E-\frac{g}{P_1P_2}\right)(P_1-P_2).
\]
The coefficient is at most $-1/2$ far left, so any nonzero
difference would grow without bound as $y\to-\infty$.
For $c_1<c_2$ we have $P_1>P_2$ far left by \eqref{eq:proots}.
At a first intersection $(P_1-P_2)'=c_2-c_1>0$, which is
impossible.

For $a>0$ we have $g(s,U)\ge a/2$ far right, so $P'\ge1$
there at sufficiently small slopes. This excludes small
slopes as $y\to+\infty$. For $a=0$ the value zero is an additional possible
limit by the crossing argument of Step~1. The larger root
increases strictly above $c_*$, so the ordering excludes it at
every larger speed. If the least wave had the smaller distinct
root, we would have $a>0$. Take $b$ strictly between the two
roots and $Y$ so large that $P_*(Y)<b$ and $Eb+g/b-c_*<0$
with a uniform margin for $y\ge Y$. For $c$ slightly below
$c_*$ the bounded solution from the left still reaches $Y$
below $b$. Indeed on a far left half-line a common compact
interval of positive slopes is invariant for all nearby speeds.
Compactness and uniqueness there give continuous dependence
at its right endpoint, followed by ordinary continuous dependence
up to $Y$. The constant $b$ bounds this solution thereafter,
contradicting minimality. This proves \eqref{eq:proots}.
At a distinct positive smaller root the derivative of the
limiting field is negative. Variation of constants for the
difference from that root, with coefficient bounded above by
a negative constant and forcing $O(\e^{-y})$, gives exponential
convergence. At the left root integrate from $-\infty$ with
forcing $O(\e^y)$. Equation \eqref{eq:ode} gives the derivative
estimates.

\head{Step 3. Variation of the reaction.}
For $s_j\to s$ any subsequential limit of least speeds gives
a wave at $s$. Indeed $m\le P_*(s_j,y)\le C\sqrt{1+|y|}$
by Lemma~\ref{lem:p}, so \eqref{eq:ode} gives local compactness.
The limiting solution is bounded by the two growth
contradictions of Step~1. Thus $c_*$ is lower
semicontinuous. For any $\eta>0$, $P_*(s,\cdot)$ is an upper
function as in Step~2 with $g(s_j,U)$ and speed $c_*(s)+\eta$
for large $j$. This proves continuity. For $c_j\to c$ with
$c_j\ge c_*(s_j)$ the slopes are bounded above by
$P_*(s_j,\cdot)$ and locally bounded below by the small-slope
estimate in Step~2. By \eqref{eq:ode} and uniqueness they
converge in $C^1_{\loc}$ to $P(s,c,\cdot)$.
Finally compare over the last $R$ physical time units with a
fresh step. For fixed $R$ this step solution converges with
its first spatial derivative at elapsed time $R$ to the
autonomous step at $s$, by the heat formula and interior
regularity. Taking $R\to\infty$ gives \eqref{eq:stepup}.
\end{proof}

\section{Propagation from a bounded interval}\label{sec:pos}

We prove the position estimates using two comparisons in physical
space. A fixed amount of mass on a bounded interval suffices to
start any finite sequence of ordinary segments. To bound the
position from above we follow a slightly faster path than the
one in Definition~\ref{def:X} and control all disturbances
that enter the region ahead of it.

\subsection{Growth from a seed}
A seed will mean a lower bound on the integral of the solution
over an interval of fixed length by a fixed positive number.
The following estimates are uniform in the center of the
interval and the starting time, as long as the evolution stays
in the stated time range.

\begin{lemma}\label{lem:massfill}
From a seed at $(t_*,x_*)$ the solution tends to one uniformly
on $|x-x_*|\le v_0(t-t_*)$ as $t-t_*\to\infty$, for some
$v_0>0$ depending on the seed bounds and \eqref{eq:g}.
At time one, for $d_1\ge1$,
\begin{equation}\label{eq:envelope}
 c\M_T(x)\le\sup_{w\ge x}u(1,w)
      \le C\big(\M_T(x-d_1)+\e^{-d_1^2/8}\big).
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:g} there is $\kappa>0$ with
$f(s,u)\ge\kappa u^2(1-u)$ uniformly. Indeed $g(s,u)/u$
is bounded below by a positive constant near a zero of
$a$ by the derivative assumption, and elsewhere by compactness.
Translate the seed to the origin. At time $N^2$ the heat
contribution alone is at least $c/N$ on $[-N,N]$ for large
$N$. With $j=\pi/(2N)$ take
\[
 w(x)=16j^2\cos^2(jx)/\kappa\quad(|x|\le N),\qquad
 w(x)=0\quad(|x|>N).
\]
Here $w''=32j^4/\kappa-4j^2w$ in the interval. If
$w\ge8j^2/\kappa$, then $\kappa w^2(1-w)\ge32j^4/\kappa$
for large $N$. Otherwise $w''\ge0$. Thus $w$ is a stationary
lower solution below the heat bound. Evolution from $w$ with
reaction $\kappa u^2(1-u)$ increases locally to one, since its
bounded stationary limit is concave and nonzero on the line.
This proves uniform filling on every fixed bounded interval.

In particular after a fixed time the solution is at least
$1/2$ on $[-1,1]$. From this bound it takes a fixed time $L$
to obtain the same bound on $[-2,2]$, and hence to reproduce
it on every unit translate in either direction. Iteration
supplies seeds at every center within distance $n$ after $nL$
additional time. Taking $v_0<1/(2L)$ leaves a time tending to
infinity for local filling at each such center.

For \eqref{eq:envelope} use
$G_1*u_0^T\le u(1)\le\e^C G_1*u_0^T$.
The lower bound follows by evaluating at the left endpoint of
each unit interval. At a point $w\ge x$, the part of the
convolution from $y<x-d_1$ is bounded by the Gaussian tail.
On the rest, the sum of the kernel suprema over successive unit
intervals is uniformly bounded.
\end{proof}

\subsection{Realizing the allowed displacements}
Suppose a seed is available at time $rT$. For a linear segment on
$[r,b]$ with $\lambda>0$ choose $0<v<2\lambda$. In a coordinate
$z$ moving at speed $v$ we use, on $0<z<R$,
\begin{equation}\label{eq:sine}
 w=\delta\e^{-vz/2}\sin(\pi z/R)
       \exp\{T[A(t/T)-A(r)-h-\lambda^2(t/T-r)]\}
\end{equation}
and extend by zero. The time factor is at most one and equals
one at $bT$. In laboratory coordinates the residual satisfies
\begin{equation}\label{eq:sineres}
 w_t-w_{xx}-f(t/T,w)
 \le(v^2/4+\pi^2/R^2+C\delta-\lambda^2)w\le0
\end{equation}
for large $R$ and then small $\delta$, since $f(s,w)\ge aw-Cw^2$.
The positive jumps of $w_x$ at the ends have the required sign.
At time $rT+1$ the heat contribution of the seed gives a positive
lower bound on any chosen fixed interval around it. This starts
\eqref{eq:sine} for $h=0$. More generally if at time zero a unit
interval has mass at least $\exp(-Th')$ with $h'<h$, we may
start the initial segment at time one since its exponential
factor there is at most $\exp(-Th+O(1))$. In both cases a new
seed is available at the end, within bounded distance of the
starting point plus $vT(b-r)$.

For a wave interval freeze at $s_0$, and choose $v<c_*(s_0)$
positive and close to $c_*(s_0)$. At equality $c_*=2\sqrt a$,
use the spatial factor of \eqref{eq:sine} alone, with
$v^2/4+\pi^2/R^2+C\delta<a(s_0)$. In the pushed case write
$c=c_*(s_0)$, $W=W_{s_0,c}$. Use the translating profile
\begin{equation}\label{eq:pushtrial}
 (W-\delta\psi)_+,\qquad
 \psi(z)=1\ \text{far left},\qquad \psi(z)=\e^{-cz/2}\ \text{far right},
\end{equation}
with smooth positive interpolation. Since
$-W'/W\to P(+\infty)>c/2$ by \eqref{eq:proots},
the truncated profile vanishes sufficiently far right.
On the set where $V=W-\delta\psi>0$ we have
\[
 V''+vV'+f(s_0,V)
 =(v-c)W'-\delta(\psi''+v\psi'+f_u(s_0,\xi)\psi)
\]
for some $\xi$ between $V$ and $W$. The bracket
is negative on both ends for small $\delta$, since
$f_u(s_0,1)<0$ and $c^2/4-vc/2+a(s_0)<0$ for $v$ close
to $c$. On the remaining compact interval $(v-c)W'>0$
suffices after decreasing $\delta$. Taking the positive part
preserves the lower inequality. These strict estimates persist
for slow times near $s_0$, by the uniform margin far left
and the fixed right cutoff.
To start \eqref{eq:pushtrial} from a seed we work on the
half-line to the right of its center. The profile has supremum
strictly below one. After a bounded wait Lemma~\ref{lem:massfill}
gives initial order up to the right cutoff and the required
boundary order at the center for all later times. We start
with $z=0$ there. At the end of the interval the translating
profile supplies a seed. Thus no lower bound on the trace far
to the left is needed.

A finite covering and subdivision of each wave interval allow
these speeds to approximate $c_*$ uniformly to any prescribed
accuracy. For a fixed partition the finitely many waits and
fixed spatial offsets cost $o(T)$ in position.
The resulting bounds hold on subsequences as well.

\begin{lemma}\label{lem:lower}
Assume \eqref{eq:g} and \eqref{eq:seedmass}, and let $H$
be a regular cost. For $s\in(0,S]$ the following implications
hold, with the cost hypotheses imposed at all $\ell>0$.
\[
 \begin{aligned}
 \limsup_{T\to\infty}H_T(\ell)\le H(\ell)
    &\ \Longrightarrow\
    \liminf_{T\to\infty,\,t/T\to s}\Xt(t)/T\ge X[H](s),\\
 \liminf_{T\to\infty}H_T(\ell)=H(\ell)
    &\ \Longrightarrow\
    \limsup_{T\to\infty}\Xt(sT)/T\ge X[H](s).
 \end{aligned}
\]
\end{lemma}

\begin{proof}
Take a time $b<s$ close to $s$ and approximate $X[H](b)$
by a restricted finite partition as in Lemma~\ref{lem:trim}.
If it uses an initial point $\ell>0$, fix $0<\alpha<\ell$
and take
$H(\ell-\alpha)<h'<H(\ell)$.
A unit interval of mass at least $\e^{-Th'}$ has left endpoint
at least $(\ell-\alpha)T$ for all large $T$ in the first
assertion. In the second it exists along a subsequence for
this particular start. Only one such choice is needed.
Otherwise start with \eqref{eq:seedmass}. The constructions
through time $bT$ produce a seed at a scaled position at least
the chosen sum minus $\alpha$ and arbitrarily small speed
errors, up to $o(1)$. The remaining time tends to infinity,
so Lemma~\ref{lem:massfill} gives any prescribed height.
Letting the errors tend to zero and $b\uparrow s$ gives
both assertions by continuity.
\end{proof}
\subsection{An upper bound for all emission times}
A full frozen wave would introduce its infinite tail ahead
of the front at every time. We keep a finite part of the
wave and estimate the error of truncation by a linear equation.

\begin{lemma}\label{lem:upperH}
Let $H$ be regular and $Y=X[H]$. Assume \eqref{eq:g},
$0\le u_0^T\le1$ and $\liminf H_T(\ell)\ge H(\ell)$
at every $\ell>0$. Then for each $\delta>0$,
\begin{equation}\label{eq:upperFW}
 \sup_{\substack{1\le t\le ST\\ x/T\ge Y(t/T)+\delta}}
       u(t,x)\longrightarrow0 .
\end{equation}
\end{lemma}

\begin{proof}
Fix $0<\eta<1$ and put $F(s)=Y(s)+\eta(1+s)$.
We first bound heat propagation to the right of $TF(t/T)$.
We then construct the part of the upper solution near the
front and estimate the source at its cutoff.

\head{Step 1. Decreasing exponential weights.}
In $w=x-TF(t/T)>0$ let $D_1$ solve
\begin{equation}\label{eq:halfheat}
 (D_1)_t=(D_1)_{ww}+F'(t/T)(D_1)_w+
                    (a(t/T)+\sigma)D_1
\end{equation}
with zero Dirichlet data at $w=0$ and bounded nonnegative
measurable initial data at $rT$. Here $\sigma>0$ is small. For every bounded
nonnegative nonincreasing $k$ on $[r,s]$,
\begin{equation}\label{eq:tilt}
 \|\e^{k(s-)w}D_1(sT)\|_\infty\le
 \|\e^{k(r+)w}D_1(rT)\|_\infty
 \exp\left(T\int_r^s(k^2-kF'+a+\sigma)\dd v\right).
\end{equation}
For constant $k$ use an exponential upper solution.
At a downward jump the weighted norm decreases or stays the
same, and step approximation gives \eqref{eq:tilt}. This
argument applies to any Lipschitz $F$. For clarity, with
bounded measurable drift the Dirichlet heat formula gives
a bounded solution on each finite time interval by iteration.
Write the drift as $\partial_w(F'D_1)$ and use the
$O(t^{-1/2})$ integral norm of the differentiated kernel.
Comparison follows by testing the difference with its positive
part on bounded intervals and exhaustion, using a growing
exponential barrier at infinity. The same comparison permits
piecewise smooth upper functions with a downward jump of
the spatial derivative and minima of upper functions.

For a source at $rT$ choose $k$ to be half the derivative of
the least concave majorant of $F$ on $[r,s]$. Then
$0\le k\le\Lip(F)/2$ and
\begin{equation}\label{eq:tiltgap}
 \int_r^s(k^2-kF'+a)\dd v\le-\eta^2(s-r)/4 .
\end{equation}
At contacts use $2k=F'\ge2\sqrt a+\eta$ almost everywhere.
On an interval off the contact set with chord slope $2k$,
the graph of $Y$ lies below its chord of slope $2k-\eta\ge0$.
By \eqref{eq:line} the average of $a$ is at most
$(k-\eta/2)^2$. Since the average of $F'$ is $2k$, the
mean integrand is at most $-k\eta+\eta^2/4\le-\eta^2/4$.

\head{Step 2. Data already ahead at time one.}
We claim that the contribution from $D_1(1,w)=u(1,w+TF(1/T))$
is uniformly $O(\e^{-c_\eta T})$ for $1\le t\le ST$ if
$\sigma$ is sufficiently small. By \eqref{eq:envelope},
for each $\ell>0$,
\begin{equation}\label{eq:onecost}
 \liminf_{T\to\infty}-T^{-1}\log\sup_{x\ge T\ell}u(1,x)
 \ \ge H(\ell),
\end{equation}
using $d_1=\alpha T$ and then $\alpha\downarrow0$.
With $k=0$ this suffices for infinite $H$ and also beyond
a large fixed slow distance when $H$ is finite.

In the finite case split the remainder into finitely many
bins $\ell\le x/T\le\ell+\eta/4$, $\ell\ge\eta$.
Put $\ell'=\ell-\eta/2$. If $\ell'\ge Y(s)$ then
$A(s)\le H(\ell')$ by \eqref{eq:line}, so again take $k=0$.
Otherwise let $k$ be half the slope of the least concave
majorant of $Y$ on $[0,s]$ with its initial value raised to
$\ell'$. Its first chord ends at some $b>0$ with
$Y(b)=\ell'+2k(0+)b$. Thus $A(b)-H(\ell')\le k(0+)^2b$
by \eqref{eq:line}. On the rest apply the calculation of
\eqref{eq:tiltgap} with $\eta=0$. We obtain
\[
 \int_0^s(k^2-kY'+a)\dd v+k(0+)\ell'\le H(\ell').
\]
The weights are bounded by $\Lip(Y)/2$. Starting at time
one omits a slow interval of length $1/T$, an $O(1)$ error
in the exponent of \eqref{eq:tilt}. Also $w/T\le\ell-3\eta/4$
in the initial bin and $k(1/T+)\le k(0+)$. Since
$H(\ell)-H(\ell')\ge d\eta/2$, \eqref{eq:onecost} proves the
claim for $\sigma S<d\eta/4$.
\head{Step 3. A finite wave profile.}
Fix $\kappa>0$ small, then decrease $\sigma$ so
$\sigma<\eta^2/8$ and, with $k_r=c_*(r)/2-\kappa>0$,
\begin{equation}\label{eq:short}
 k_r^2-k_r F'(v)+a(v)+\sigma\le-\sigma
 \quad\text{a.e. on }[r,\min(S,r+\rho)]
\end{equation}
for some uniform $\rho>0$. This follows from $F'\ge c_*+\eta$,
$k_r^2-k_rc_*(r)+a(r)\le\kappa^2$ and uniform continuity.

Take a smooth partition of unity in slow time subordinate
to a fine finite cover with centers $s_i$. Form the corresponding
convex combination $P(s,y)$ of $P_*(s_i,y)$. These functions have a common upper bound and
the uniform lower bound $m>0$ of Lemma~\ref{lem:frozen}. By
convexity of $EP+g/P$ in $P>0$ and \eqref{eq:ode},
\begin{equation}\label{eq:test}
 -P_y+EP+g(s,U)/P\le c_*(s)+\eta/4,\qquad
 P(s,y)\ge k_s+\kappa/2\quad(y\ge Y_0).
\end{equation}
For the first inequality use the oscillation of $c_*$ and
$g/m$ on each member of the cover. The second follows from
\eqref{eq:proots} at the finitely many centers for sufficiently
fine cover and large $Y_0$.

Define $\Phi(s,z)=U(y)$ by $z=\int_0^y P(s,l)^{-1}\dd l$.
Thus $-\Phi_z=P\Phi(1-\Phi)$, and
\[
 |\Phi_s|\le C(1+|z|)\Phi(1-\Phi),\qquad
 \Phi+|\Phi_z|+|\Phi_{zz}|\le C\e^{-(k_s+\kappa/2)z}
 \quad(z\ge0).
\]
Indeed $P_s,P_y$ are bounded, and integrating the second
inequality of \eqref{eq:test} bounds $U$ on the right.
The first yields
$-F'\Phi_z-\Phi_{zz}-f(s,\Phi)\ge(3\eta/4)m\Phi(1-\Phi)$.

With $z=w-B_1$ let $\Psi=\min(1,(1+\gamma)\Phi(s,z))$.
Choose $\gamma>0$ small, then $B_1$ large so $\Psi=1$ for
$w\le0$. Multiply $\Psi$ by a smooth cutoff between zero and
one, equal to one up to $z=R$ and zero beyond $R+1$, with
bounded first two derivatives independent of $R$. Retain the
notation $\Psi$ and put
$\cL=\partial_t-\partial_{ww}-F'(t/T)\partial_w$.
For $z\le R$ and $\Psi<1$ we have
\begin{equation}\label{eq:core}
 \cL\Psi-f(s,\Psi)\ge c_\eta\Phi(1-\Phi)
\end{equation}
at fixed large $R$ for sufficiently large $T$.
Indeed $f(s,(1+\gamma)\Phi)-(1+\gamma)f(s,\Phi)$
is at most $C\gamma\Phi(1-\Phi)$ where $(1+\gamma)\Phi\le1$,
using $f_u(s,1)<0$ near one. The time derivative costs
$C(1+B_1+R)\Phi(1-\Phi)/T$. In the cutoff interval the residual
is bounded below by $-S_R$ with
\[
 S_R(s,w)=C\e^{-(k_s+\kappa/2)R}\1_{[R,R+1]}(z).
\]
\head{Step 4. The cutoff error.}
Add the source $S_R$ to \eqref{eq:halfheat} with the initial
values of Step~2. The resulting solution satisfies
\begin{equation}\label{eq:Dsmall}
 \lim_{R\to\infty}\limsup_{T\to\infty}
       \sup_{1\le t\le ST,\,w>0}D_1(t,w)=0 .
\end{equation}
For $s-r\le\rho$, use $k_r$ in \eqref{eq:tilt}. The initial
weighted source is $O(\e^{-\kappa R/2})$ and integration
in physical time costs at most $1/\sigma$ by \eqref{eq:short}.
For $s-r\ge\rho$, \eqref{eq:tiltgap} gives a total bound
$CST\exp(CR-\eta^2\rho T/8)$.

We compare with $\min(1,\Psi+D_1)$ on $w>0$. The initial
and boundary orders hold. Where the sum is below one,
\[
 f(s,\Psi+D_1)-f(s,\Psi)-(a+\sigma)D_1
 \le(C\Psi+CD_1-\sigma)D_1 .
\]
This is nonpositive for small $\Psi,D_1$, in particular
throughout the cutoff interval for sufficiently large $R,T$.
Otherwise $\Phi$ is bounded away from zero and
$\Phi\le(1+\gamma)^{-1}$. Then \eqref{eq:core} absorbs the
error by \eqref{eq:Dsmall}. This proves the upper inequality.
Choose $\eta(1+S)<\delta$. The region in \eqref{eq:upperFW}
is beyond the cutoff for fixed $R$ and sufficiently large
$T$. Comparison and \eqref{eq:Dsmall} conclude the proof.
\end{proof}

\subsection{Uniform convergence and filling behind the front}
Lemmas~\ref{lem:lower} and~\ref{lem:upperH} prove \eqref{eq:limits}.
If $Z=X$, they also give \eqref{eq:position} along sequences
with $t/T$ tending to a positive limit. For $t/T\to0$ the
upper bound is still valid and $u(t,0)\ge\max \Theta$ for $t\ge t_0$
by Lemma~\ref{lem:massfill}. This proves uniformity by compactness,
using the two endpoint heights of $\Theta$. For nonincreasing
traces with $u_0^T(x)\to1$ as $x\to-\infty$ uniformly in $T$,
we can choose one fixed negative $x_-$ with
$u(t,x_-)\ge(G_t*u_0^T)(x_-)\ge\max\Theta$ for $0<t\le t_0$. For the upper bound for $0<t\le1$, split the
convolution in $u\le\e^{Ct}G_t*u_0^T$ at $\alpha T$. On the
right $u_0^T(x)\le\M_T(\alpha T-1)$ almost everywhere.
This gives uniform smallness beyond $2\alpha T$ for every
$\alpha>0$.

When $Z=X$ we also have, uniformly on compact slow intervals
in $(0,S]$, for every fixed $\delta>0$,
\begin{equation}\label{eq:fill}
 \inf_{0\le x\le T(X(s)-\delta)}u(sT,x)\longrightarrow1
\end{equation}
whenever the interval is nonempty. To see this take any sequence
$s\to s_*>0$, $x/T\to l$ in this region. If $l>0$, choose
$r<s_*$ with $X(r)=l$. At time $rT$ the half-height is
within $o(T)$ of $x$ and gives a seed by \eqref{eq:grad}.
For $l=0$ use the original seed. Lemma~\ref{lem:massfill}
then proves \eqref{eq:fill}.

\section{When does a tail determine a single motion?}\label{sec:costs}

The estimates so far leave a possible gap between $Z$ and $X$.
Even if the mass varies with $T$, each individual displacement
uses at most one point of the initial tail.

\subsection{Necessity of equality of the two paths}
Suppose $X>Z$ somewhere. We first find an observation time
at which every maximizing choice in \eqref{eq:startcompact}
uses the same initial position.

\begin{lemma}\label{lem:exposed}
If $X\ne Z$, there is $s\in(0,S)$ such that the maximum
in \eqref{eq:startcompact} for $X$ has a unique pair
$(s,\ell_*)$, with $\ell_*>0$ and $\Hm(\ell_*)<\Hp(\ell_*)$.
\end{lemma}

\begin{proof}
For $\eta>0$ put
\[
 F(v)=X(v)-Z(v)-\eta v,\qquad M(v)=\max_{0\le w\le v}F(w).
\]
Choose $\eta$ so small that $M(S)>0$. Since $M$ is
Lipschitz and $M(0)=0$, we have $M'>0$ on a set of positive
measure. Choose $s\in(0,S)$ with $M'(s)>0$ and $X'(s)$
defined. If $F(s)<M(s)$, then $M$ is locally constant at $s$,
a contradiction. Thus $F(s)=M(s)\ge F(r)$ for $r<s$, giving
\begin{equation}\label{eq:strictrecord}
 X(s)-Z(s)>X(r)-Z(r)\qquad (0\le r<s).
\end{equation}
In particular
\[
 X(s)> X(r)+D(r,s)
\]
since $Z(s)\ge Z(r)+D(r,s)$. Thus every maximizing pair has
$r=s$ and $\ell>0$. Its cost $h=\Hm(\ell)$ is positive.
The first chord of the majorant in \eqref{eq:effective} must
reach $s$. Otherwise at its first positive contact $b<s$
the displacement up to $b$ is at most $X(b)$. Beyond $b$ the
majorant restricts to the majorant on $[b,s]$, since its
noncontact intervals there are chords with contact endpoints.
Hence the remaining displacement is at most $D(b,s)$ by the
finite approximations in \eqref{eq:Ed}. The chord is
therefore an active initial segment. By Proposition~\ref{prop:reg}
its exponent is uniquely determined as the smaller root of
$\lambda^2-X'(s)\lambda+a(s)=0$. Hence
$\ell_*=X(s)-2s\lambda$ is unique. Equal costs there would
allow the same arrival for $Z$, contradicting \eqref{eq:strictrecord}.
\end{proof}

To complete the necessity assertion of Theorem~\ref{thm:selection},
take $\alpha,\delta>0$ small with
$\Hp(\ell_*-\alpha)>\Hm(\ell_*+\alpha)+2\delta$ and
$\ell_*-\alpha>0$. This is possible by regularity.
On a subsequence, monotonicity gives
$H_T\ge\Hm+\delta$ throughout
$[\ell_*-\alpha,\ell_*+\alpha]$. Add to $\Hm$ a nonnegative
triangular function supported on this interval, positive at
$\ell_*$, of height at most $\delta$ and Lipschitz constant
at most $d/2$. The resulting cost $H'$ is regular and on
this subsequence $\liminf H_T\ge H'$ everywhere on $(0,\infty)$.
By attainment in \eqref{eq:startcompact} and strict decrease
in Lemma~\ref{lem:cap},
\[
 X[H'](s)<X(s).
\]
Indeed equality would require a maximizing pair for $\Hm$
at which the cost did not increase. Lemma~\ref{lem:upperH}
now bounds the upper limit along the subsequence strictly
below the full upper limit in \eqref{eq:limits}, for every
fixed height.
\subsection{A threshold for fixed data}
For fixed data the question reduces to the two numbers
$\underline k,\overline k$ defined after Definition~\ref{def:mass}.
Put $W_\infty(s)=D(0,s)$ and write $W_k$ for the position
with cost $k\ell$, $0<k<\infty$. These functions of slow time
will always have a single subscript, in distinction to the
profiles $W_{s,c}$. The threshold can be computed from the step
motion and the growth history alone. Set $G_k(0)=0$ and
\begin{equation}\label{eq:Gk}
 \begin{aligned}
 G_k(s)&=\int_0^s\left(2\sqrt{w_{0,s}}+
               \frac{(\sqrt{w_{0,s}}-k)_+^2}{k}\right)\dd v,\\
 k_c&=\sup_{s>0}\inf\{k>0:G_k(s)\le W_\infty(s)\}.
 \end{aligned}
\end{equation}
Here $w_{0,s}(v)$ is the derivative at $v$ of the least
concave majorant of $A$ on $[0,s]$. The inner set contains
all positive $k\ge\sqrt{\max_{[0,s]}a}$ by \eqref{eq:Ed}.

\begin{theorem}\label{thm:fixedgeneral}
Assume \eqref{eq:g} on each finite slow interval and
$a\not\equiv0$ on $[0,\infty)$. Let $u_0$ be fixed and
satisfy \eqref{eq:seedmass}.
The scaled rightmost positions have finite limits at every
positive slow time for one fixed height if and only if
\begin{equation}\label{eq:fixedtest}
 \underline k>0,\qquad
 \underline k=\overline k\ \text{ or }\ \underline k\ge k_c .
\end{equation}
Then the limit at every height is $W_{\underline k}$.
It agrees with $W_\infty$ throughout exactly when
$\underline k\ge k_c$. The uniform and instantaneous conclusions
\eqref{eq:position} and \eqref{eq:vel} apply on each finite
interval with the time restrictions of Theorem~\ref{thm:selection}.
\end{theorem}

\begin{proof}
We first optimize over the starting position. For $k>0$,
\begin{equation}\label{eq:Gkbest}
 \begin{split}
 \max_{0\le h\le A(s)}\{h/k+\cE(0,s;h)\}&=G_k(s),\\
 W_k(s)&=\max_{0\le r\le s}\{G_k(r)+D(r,s)\}.
 \end{split}
\end{equation}
Indeed write $w=w_{0,s}$ and $w_h=\min(w,m(h))$.
The first objective integrates $(w-w_h)/k+2\sqrt{w_h}$.
For each $v$ it is optimal to take $w_h=\min(w,k^2)$.
The value $h=\max_{0\le v\le s}(A(v)-k^2v)$ realizes this
choice. If $h>0$ then $m(h)=k^2$, and otherwise $m(0)\le k^2$.
This proves both identities by \eqref{eq:cap} and
\eqref{eq:startcompact}.

By concatenation $W_k=W_\infty$ throughout exactly when
$G_k\le W_\infty$ throughout. The latter is equivalent to
$k\ge k_c$ by monotonicity and continuity in $k$. Suppose
$0<k<j\le\infty$ and $W_k=W_j$ throughout. If the common
position exceeds $W_\infty$ somewhere, then $j<\infty$.
At such a time take a maximizing $r$ for $W_j$ in
\eqref{eq:Gkbest}. We have $G_j(r)>\cE(0,r;0)$ since
$\cE(0,r;0)+D(r,s)\le W_\infty(s)$. Thus $w_{0,r}>j^2$
on a set of positive measure, whence $G_k(r)>G_j(r)$.
Using the same $r$ contradicts equality of the positions.
Theorem~\ref{thm:selection}, applied on each finite interval,
now gives \eqref{eq:fixedtest} and its consequences for
$\underline k>0$.

If $\underline k=0$, take $0<r<s$ with $A(r)>0$.
For every $\ell>0$ there is a subsequence on which
$H_T(\ell)\to0$. Fix $0<h<A(r)$. The first chord in
\eqref{eq:effective} on $[0,r]$ with cost $h$ has positive
exponent since $m(h)>0$. Starting \eqref{eq:sine} on a unit
interval at or beyond $\ell T$ with mass at least $\e^{-Th/2}$
and allowing the seed at arrival to grow until $sT$ gives
$\limsup \Xt(sT)/T\ge\ell$. This excludes a finite limit.
\end{proof}

When $a\equiv0$, every trace with $\underline k>0$ gives
the step motion by \eqref{eq:Gkbest} and
Theorem~\ref{thm:selection}, since $G_k=0$ for $0<k<\infty$.
At zero lower rate the example
$g=u$ already admits every wave speed $c>c_*$. The fixed
trace $W_{0,c}$ has rate zero by \eqref{eq:proots}, and its
scaled position tends to $cs$.

For nondecreasing $a$, $w_{0,s}=A(s)/s$, so $G_k(s)$ equals
$ks+A(s)/k$ if $k<\sqrt{A(s)/s}$ and $2\sqrt{sA(s)}$ otherwise.
Solving the inequality in \eqref{eq:Gk} gives
\begin{equation}\label{eq:kc}
 k_c=\sup_{s>0}
 \frac{W_\infty(s)-\sqrt{W_\infty(s)^2-4sA(s)}}{2s}.
\end{equation}
For example, when $a$ and $c_*$ are constant with $a>0$,
this is precisely $\nu_-(0,c_*)$. For $k$ below this threshold
the speed is $k+a/k$ by \eqref{eq:Gkbest}.

Even with $a(s)=s$ the threshold can be finite. To see this
take $b(s)=2(1+s)/5$. Use Proposition~\ref{prop:implicit}
in Appendix~\ref{sec:noncubic} with $h(u)=10^{-3}u^2\cos u$
to choose $B(s)$ in $g=s+2B(s)^2u+h(u)$. Its hypotheses
hold since $s/b(s)^2\le25/16$ and
$\|(h/u)'\|_\infty\le 10^{-3}<b^2/20$. The least speed
is $2\sqrt s$ on $[1/4,4]$ and $b+s/b$ outside, so $c_*\ge b$.
Consequently $W_\infty(s)\ge 2(s+A(s))/5$.
Rationalizing \eqref{eq:kc} gives $k_c\le5$. For instance
\[
 u_0(x)=
 \begin{cases}
 1,&x<1,\\
 \exp[-x(6+\tfrac14\sin(\log x))],&x\ge1
 \end{cases}
\]
is nonincreasing with $\underline k=23/4$ and
$\overline k=25/4$ by the unit-interval bounds following
Definition~\ref{def:mass}. It selects the step motion.
For the same $a(s)=s$ with $g=s+u$, the calculation of
$k_c=\infty$ in Corollary~\ref{cor:fixed} shows by
\eqref{eq:fixedtest} that this trace has no single limiting
motion on the whole time axis.

\section{Decay just ahead of the front}\label{sec:exterior}

It remains to prove \eqref{eq:vel}. The $o(T)$ position error
in \eqref{eq:position} may be large on a unit interval of
physical time. We therefore work first with the logarithmic derivative
at very small amplitudes. The initial costs may still oscillate
when the position has a limit.

Assume henceforth in Sections~\ref{sec:exterior}
and~\ref{sec:speed} that $Z=X$ under the hypotheses of
Theorem~\ref{thm:selection}. Given any sequence $T\to\infty$,
pass to a subsequence on which $H_T$ converges at all
positive rationals, allowing infinity. Put
\begin{equation}\label{eq:subcost}
 H(\ell)=\sup_{0<q<\ell,\,q\in\mathbb Q}\lim H_T(q)
 \quad(\ell>0),\qquad H(0)=0 .
\end{equation}
This nondecreasing left continuous cost satisfies
$\Hm\le H\le\Hp$ by regularity, so $X[H]=X$ by
\eqref{eq:startcompact}. At any $x_T/T\to\ell>0$,
\begin{equation}\label{eq:subone}
 \liminf -T^{-1}\log u(1,x_T)\ge H(\ell),
\end{equation}
by \eqref{eq:envelope} applied from rational points to the
left. The proof of \eqref{eq:line} uses only $X=X[H]$ and
the constraint \eqref{eq:prefix}. Thus \eqref{eq:line} holds
even if this $H$ fails \eqref{eq:lowercost}.

By Lemma~\ref{lem:trim}, $\Hm(X(s))>A(s)$ for $s>0$.
For every compact interval $K_0\subset(0,S]$ we may therefore
choose $\rho,\delta>0$ such that
\begin{equation}\label{eq:marginI}
 H(\ell)\ge\Hm(\ell)\ge A(s)+\delta
 \qquad(s\in K_0,\ \ell\ge X(s)-\rho).
\end{equation}
We work over such an interval, enlarged slightly at its
interior endpoints when needed.
\subsection{The cost of reaching an exterior point}
Fix $\xi=X(s)+z$ with $0<z\le z_0$. Consider starts
$(r,l,h)=(r,X(r),0)$, $0\le r<s$, and
$(0,\ell,H(\ell))$ with $0<\ell\le\xi$, $H(\ell)<\infty$.
Use only those for which the straight line from $(r,l)$
to $(s,\xi)$ lies on or above $X$ throughout. Define
\begin{equation}\label{eq:rate}
 I(s,\xi)=\min\left\{h+\frac{(\xi-l)^2}{4(s-r)}
                           -A(s)+A(r)\right\}.
\end{equation}
Write $K(s,\xi)$ for the set of half-slopes
$k=(\xi-l)/(2(s-r))$ of minimizing lines.

A line of duration $z/L$ from the front is available for fixed
$L>\Lip(X)$ and small $z_0$, and gives $I\le C z$.
Costs of ordinary lines tend to infinity as $r\uparrow s$
locally uniformly for $z>0$. Hence the minimum is attained
by compactness and lower semicontinuity, counting $\ell=0$
as an ordinary start. All costs are nonnegative by
\eqref{eq:line}, and equality would give a permitted arrival
beyond $X(s)$. Thus $I>0$. Choose $Cz_0<\delta/4$ with
$\delta$ as in \eqref{eq:marginI}. Every minimizing initial
start then has $\ell<X(s)-\rho$. All minimizing half-slopes
are bounded below by $\min(c_0/2,\rho/(2S))>0$.

To estimate the solution from above we need to consider every
emission time, including starts whose straight lines would
cross the front. Remove the line constraint and allow initial
starts beyond $\xi$ as well. With $k$ ranging over bounded,
nonnegative, nonincreasing functions on $[r,s]$, put
\begin{equation}\label{eq:dual}
 \begin{split}
 \cJ_{r,l,h}(s,\xi)=h+\sup_k\bigg\{&
     \int_r^s (kX'-k^2-a)\dd v\\
     &+k(s-)(\xi-X(s))-k(r+)(l-X(r))\bigg\}.
 \end{split}
\end{equation}

\begin{lemma}\label{lem:dual}
On this exterior region, $I=\inf_{r,l,h}\cJ_{r,l,h}$ and
$I$ is continuous. For each fixed interior point and $b\to0$
there are numbers $\mu_b$ such that
\begin{equation}\label{eq:minor}
 I(s,\xi+b)\ge I(s,\xi)+\mu_b b,\qquad
 \dist(\mu_b,K(s,\xi))\longrightarrow0 .
\end{equation}
\end{lemma}

\begin{proof}
For $l<\xi$ let $B$ be the least concave majorant of $X$ on
$[r,s]$ with endpoint values raised to $l,\xi$. It is
nondecreasing. Integration by parts against $-\dd k\ge0$
bounds the linear terms in \eqref{eq:dual} by $\int_r^s kB'$.
Equality holds for $k=B'/2$, whose variation in the interior
is supported on contacts. Completing the square gives
\begin{equation}\label{eq:termweight}
 \begin{aligned}
 \cJ_{r,l,h}&=h+\int_r^s((B')^2/4-a)\dd v,\\
 k(s-)&=\tfrac12\min\left\{\frac{\xi-l}{s-r},\
          \inf_{r<v<s}\frac{\xi-X(v)}{s-v}\right\}.
 \end{aligned}
\end{equation}
The final straight portion of $B$ starts either at $r$ or at
a later contact. In the latter case the preceding cost is
nonnegative. Indeed on each interval off the contact set use
\eqref{eq:line}, paying $h$ on the first if $l>X(r)$,
and on the contact set use $X'\ge2\sqrt a$ almost everywhere.
Thus $\cJ_{r,l,h}\ge I$, with the straight line cost itself
when the line is permitted. For $l\ge\xi$, $k=0$ already
gives a lower bound $\delta$ by \eqref{eq:marginI}.
This proves the equality of infima.

Lower semicontinuity of $I$ follows by compactness of minimizing
starts. For upper semicontinuity keep such a start fixed in
\eqref{eq:dual}. Nearby maximizing weights are bounded by
half the larger of $\Lip(X)$ and $(\xi-l)/(s-r)$ at the
corresponding endpoint. This follows from the initial slope
in \eqref{eq:endpoints}, since $l\ge X(r)$. Rescale
to a common interval. The linear part varies uniformly on
this bounded monotone class by integration by parts and
continuity of $X$, and the remaining integrals do also.
Hence $\cJ$ at the fixed start is continuous.

For \eqref{eq:minor} select a minimizing start at $\xi+b$.
In its dual functional use the maximizing weight for $\xi$
at that same start. Its terminal value $\mu_b$ gives the
inequality. Each limit of these starts minimizes at $\xi$
by continuity and lower semicontinuity of the initial cost.
The terminal weight in \eqref{eq:termweight} varies continuously
with the start near these limits. Indeed $\xi-X(s)>0$, so
$(\xi-X(v))/(s-v)\to\infty$ as $v\uparrow s$. Thus we may
restrict the infimum to times bounded away from $s$, including
$v=r$ by continuity. For a permitted limiting line the terminal
weight is its half-slope. This gives the distance assertion.
\end{proof}
\subsection{Exponential order and logarithmic slopes}
The minimization describes both the size of $u$ and a range
of possible spatial derivatives. The derivative estimate needs
a separate argument even where the minimizing line is unique.

\begin{proposition}\label{prop:rate}
Along the subsequence of \eqref{eq:subcost}, locally uniformly
for $s\in K_0$ and $0<\xi-X(s)<z_0$,
\begin{equation}\label{eq:Ilaw}
 -T^{-1}\log u(sT,\xi T)\longrightarrow I(s,\xi).
\end{equation}
At converging slow coordinates in this region the values of
$-u_x/u$ are bounded, with all limits in
$[\min K(s,\xi),\max K(s,\xi)]$ at the limiting point.
The limit \eqref{eq:Ilaw} also holds with $u(sT,\xi T)$
replaced by $\sup_{x\ge T\xi}u(sT,x)$.
\end{proposition}

\begin{proof}
We establish the lower and upper bounds on the solution, then
estimate its derivative over a shorter final time interval.

\head{Step 1. Lower bound on the solution.}
At the limit of the observation points choose a minimizing line
with half-slope $k>0$. For an ordinary start $r>0$ we have
a seed at distance $o(T)$ from $TX(r)$ by \eqref{eq:position}
and \eqref{eq:grad}. For $(r,l,h)=(0,0,0)$ use
\eqref{eq:seedmass}. For $(0,\ell,H(\ell))$ with $\ell>0$
we must locate mass near $T\ell$.
We have
$H(\ell+\alpha)>H(\ell)$ for all $\alpha>0$. Indeed if $H$
were constant just to the right, increasing the start slightly
would preserve the line constraint and strictly reduce the
cost. Thus there are rational points arbitrarily close on the
left and right with limiting costs respectively at most and
strictly above $H(\ell)$. For small $\tau>0$ this gives a unit
interval at distance at most $\alpha T+1$ from $T\ell$ of
mass at least $\e^{-T(H(\ell)+\tau)}$, for all large $T$.
Here $\tau$ is chosen smaller than the strict cost gap on
the right.

After one heat time unit use \eqref{eq:sine}, changing
$\lambda^2$ to $k^2+\eta$ and, for an initial start, increasing
$h$ by $2\tau$. The time factor stays at most one by
\eqref{eq:line}, including at nearby terminal times by the
strict margin near $s$. Choose the physical speed so the
midpoint of the moving interval reaches the observation point.
It differs from $2k$ by $O(\alpha)+o(1)$. For fixed $\eta>0$
take $\alpha$ sufficiently small, then $R$ large and the
amplitude small. The residual in \eqref{eq:sineres} is
nonpositive with $k^2+\eta$ in place of $\lambda^2$.
At the midpoint we therefore have
\[
 \limsup_{T\to\infty}-T^{-1}\log u(t,x)
 \le I(s,\xi)+\eta(s-r)+2\tau
 \qquad\big((t,x)/T\to(s,\xi)\big).
\]
Let $\tau,\eta$ decrease to zero.

\head{Step 2. Upper bound on the solution.}
Fix small $\alpha,\sigma>0$ and work on
$w=x-T(X(t/T)+\alpha)>0$ from time one.
Lemma~\ref{lem:upperH} gives $f(t/T,u)\le(a(t/T)+\sigma)u$
there for large $T$. Multiply $u$ by a smooth cutoff vanishing
near $w=0$ and equal to one for $w\ge1$. By \eqref{eq:grad}
the product is bounded above by the solution of
\eqref{eq:halfheat} with $F'=X'$, the cut-off initial values
and source $C\1_{[0,1]}(w)$.
For the source at time $rT$ with $s-r$ bounded below, use
\eqref{eq:tilt} with the maximizing weight in \eqref{eq:dual}
for $(r,X(r),0)$. Its bound is uniform for observations on a
compact subset of the region. At any $x\ge T\xi$, the logarithm
of this contribution divided by $T$ is at most
\[
 -\cJ_{r,X(r),0}(s,\xi)+\sigma S+C(\alpha+T^{-1}).
\]
For short durations first take a constant weight large enough
that its product with the minimum distance $\xi-X(s)$ exceeds
$\sup I+1$ on the compact set. Then take $\alpha$ and the
durations sufficiently small. For this constant $k$ the
scaled logarithm is at most
$-k(\xi-X(s)-\alpha)+C_k(s-r)+O(1/T)\le-\sup I$
for large $T$, by \eqref{eq:tilt}. Integrating the source
costs only a factor $O(T)$.

For the initial data choose $R_0$ so large that
$\Hm(R_0)>A(S)+\sup I+2$. Beyond $TR_0$ use
\eqref{eq:onecost} and weight zero. Divide the remaining
initial data into $O(\sqrt T)$ intervals of length at most
$\sqrt T$. For each $T$ select one interval whose
contribution has largest supremum on the observed right
half-line. The sum is bounded by this supremum times
$O(\sqrt T)$. Along a sequence of observations tending to
$(s,\xi)$, pass to a subsequence on which the left endpoint
of the selected interval divided by $T$ tends to $l$.
All its points have the same scaled limit. By \eqref{eq:subone}
the limiting lower bound on the cost of this interval is
$H(l)$, with the trivial bound zero at $l=0$.
If $H(l)=\infty$, weight zero suffices. Otherwise,
for $l<\xi$ use the maximizing weight for $(0,l,H(l))$
at the limiting observation, rescaled linearly from $[0,s]$
to the actual slow interval starting at $1/T$. The linear
terms in \eqref{eq:tilt} converge by integration by parts,
as in Lemma~\ref{lem:dual}. The bin width gives an $o(1)$
error in slow space. For $l\ge\xi$ take weight zero and use
\eqref{eq:marginI}. In either case the upper limit of the
scaled logarithm is at most
$-I(s,\xi)+\sigma S+C\alpha$ with $C$ independent of
$\alpha,\sigma$. All terminal weights are nonnegative, so
the bound holds uniformly farther right too. Taking
$\alpha,\sigma\downarrow0$ proves \eqref{eq:Ilaw}.

\head{Step 3. The gradient.}
On nested compact neighborhoods in the exterior let
$u\le\e^{-cT}$ on the larger and $u\ge\e^{-CT}$ on the
smaller. For fixed small $h>0$ propagate $u$ over the last
$hT$ units by diffusion and linear growth $a$ alone, obtaining
$L_h$. On the smaller neighborhood, for $h$ sufficiently small,
\begin{equation}\label{eq:heatclose}
 |u-L_h|+|u_x-(L_h)_x|\le\e^{-c'T}u
\end{equation}
for some $c'>0$. Indeed the omitted source is $O(u^2)$.
For time lag $l\le hT$ and distances less than $\alpha T$,
choose $h,\alpha$ small enough to stay in the larger set and
bound one factor by $\e^{-cT}$. For the other use
$G_l*u(t-l)\le u(t)$ and \eqref{eq:heatgrad} with $b=u(t,x)$.
The resulting relative error is bounded by a polynomial in
$T$ times $\exp((\|a\|_\infty h-c)T)$. The outer Gaussian
tails, also for the derivative, cost at most a polynomial
times $\exp((\|a\|_\infty h-\alpha^2/(8h))T)$ in absolute
value. Taking $h$ last proves \eqref{eq:heatclose}.

The function $-T^{-1}\log L_h(sT,\xi T)$ has second $\xi$
derivative at most $1/(2h)$. Indeed after extraction of the
Gaussian quadratic the logarithm of the remaining exponential
integral is convex by H\"older's inequality. The first
derivative differs from $-u_x/u$ by $o(1)$ by
\eqref{eq:heatclose} and \eqref{eq:grad}. The upper tangent
bound with remainder $b^2/(4h)$, applied at increments $b$
of both signs, now bounds these derivatives by fixed secants
and an $O(|b|/h)$ error. Every limit $p_0$ satisfies
\[
 I(s,\xi+b)\le I(s,\xi)+p_0 b+b^2/(4h).
\]
Combining with \eqref{eq:minor} and letting $b$ tend to
zero first from the right and then from the left gives
$p_0\ge\min K(s,\xi)$ and $p_0\le\max K(s,\xi)$.
\end{proof}
\subsection{Limiting exponents on approach to the front}
A minimizing line of positive limiting duration must become
active. A line of vanishing duration has a different lower
bound on its cost. These two observations give the boundary
information needed at small heights.

\begin{lemma}\label{lem:edge}
Suppose $X$ is differentiable at $s\in(0,S)$ with
$a_0=a(s)>0$. Write $c=X'(s)$ and $n=\nu_-(s,c)$.
For $v\to s$, $z\downarrow0$ and $k\in K(v,X(v)+z)$,
\begin{equation}\label{eq:Kedge}
 \liminf k\ge n,\qquad k\to n\quad\text{if }c>c_*(s).
\end{equation}
\end{lemma}

\begin{proof}
We have $I(v,X(v)+z)\le C z$. A limiting minimizing line
of positive duration therefore satisfies the equalities
of an active segment, with limiting cost $h$. For an initial
line $h\ge\Hm(\ell)$ at the limiting start, even if $\ell=0$.
The prefix inequalities follow from \eqref{eq:line} before
passage to the limit. Strict cost reduction is impossible by
\eqref{eq:startcompact} and Lemma~\ref{lem:cap}. Thus the
limit is active for $\Hm$ and its half-slope is $n$ by
Proposition~\ref{prop:reg}. A line of duration $l\to0$
is ordinary and has half-slope $(c+o(1)+z/l)/2$ by
\eqref{eq:strictdiff}. This proves the lower bound.

If $c>c_*(s)$, $V_{\Hp}$ is continuous at $s$ by
Proposition~\ref{prop:reg} and $Z=X$. At each nearby $v$ take
a maximizing arrival for $\Hp$. Its length is bounded below
by Step~1 of Proposition~\ref{prop:reg} since
$V_{\Hp}(v)-c_*(v)$ stays positive and bounded away from zero.
Its exponent tends to $n$ by \eqref{eq:support} and
\eqref{eq:defV}. For an initial arrival at $v$ from $\ell$,
if $H(\ell)<\Hp(\ell)$, Lemma~\ref{lem:cap} and
\eqref{eq:startcompact} give
\[
 X[H](v)\ge\ell+\cE(0,v;H(\ell))
 >\ell+\cE(0,v;\Hp(\ell))=X[\Hp](v)=X(v),
\]
contrary to $X[H]=X$. Thus the initial cost is the same.
Raising the endpoint by $z$ keeps the line above $X$ by
\eqref{eq:support}. Thus $I(v,X(v)+z)\le(n+o(1))z$ by
\eqref{eq:rate}. For a short line put
$c_l=(X(v)-X(v-l))/l$, $a_l=(A(v)-A(v-l))/l$. Its cost
divided by $z$ is
\[
 \frac{c_l}2+\frac{z}{4l}+\frac lz\left(\frac{c_l^2}4-a_l\right)
 \ge\frac{c_l+\sqrt{c_l^2-4a_l}}2
 \longrightarrow\nu_+(s,c)>n .
\]
Here $c>2\sqrt{a_0}$ guarantees the strict gap. Hence no such
line minimizes, proving \eqref{eq:Kedge}.
\end{proof}

\section{From small amplitudes to instantaneous velocity}\label{sec:speed}

To use \eqref{eq:x} we need to invert the solution in space.
There may be many crossings of a given height at early times.
We first find an interval about the right front on which the
solution is strictly decreasing and obtain a quantitative
bound on its slope. We then compare reciprocal slopes with
those of frozen waves. We continue along the subsequence of
\eqref{eq:subcost}.

\subsection{Local order and inversion}
We work over a compact slow interval in $(0,S]$ and use the
results of Section~\ref{sec:exterior} on a slightly larger
one. All bounds in the following lemma are on this time range.

\begin{lemma}\label{lem:strip}
For some $\gamma_0,\delta_0,m>0$ and all sufficiently large
$T$, $u_x(t,x)<0$ for $|x/T-X(t/T)|\le\gamma_0$.
The rightmost inverse there exists for $|y|\le\delta_0T$
and satisfies
\begin{equation}\label{eq:pbound}
 m\le p(t,y)\le C\sqrt{1+|y|}.
\end{equation}
\end{lemma}

\begin{proof}
We prove strict order by reflection, followed by a comparison
for a normalized derivative.

\head{Step 1. Reflection.}
Fix $s=t/T$ and $x$ in the asserted band.
Choose a small fixed $h>0$, then $\gamma_0$ sufficiently
small compared with $h$ and $\min X$ on the interval. Thus
\[
 c_0h/2\le x/T-X(s-h)\le C h,\qquad 2Ch<z_0,
 \qquad 2x/T\ge X(s)+\gamma_0 .
\]
We compare $u$ at $x-l,x+l$, $0\le l\le x$, from time
$(s-h)T$ to $sT$. At the starting time, if
$(x-l)/T\ge X(s-h)+\alpha$ with small fixed $\alpha>0$,
the entire segment lies in a compact subset of the exterior
band. There $u_x<0$ by Proposition~\ref{prop:rate} and the
positive lower bound on minimizing half-slopes. Otherwise
the value at $x+l$ is at most $\e^{-cT}$ for a fixed $c>0$
independent of $\alpha$, by the same proposition at distance
$c_0h/2$ and its uniform upper bound farther right.
The value at $x-l$ is at least $\e^{-C_1\alpha T}$ for
large $T$. Indeed use \eqref{eq:fill} up to slow position
$X(s-h)-\alpha$. In the remaining band use the heat contribution
of a seed at the half-height at time $(s-h-\alpha)T$,
at distance at most $C_2\alpha T$ by \eqref{eq:position}
and Lipschitz continuity of $X$. Choose $\alpha$ small to
give strict initial order for $l>0$.

At $l=x$ the order persists by filling at zero and exterior
smallness at $2x$, using monotonicity of $X$. At $l=0$ there
is equality. The difference solves a linear parabolic
equation in $l$ with bounded potential. Comparison and the
boundary point lemma at $l=0$ give $-2u_x(t,x)>0$.

\head{Step 2. A lower bound entering from the right.}
As in Step~2 of the proof of Lemma~\ref{lem:p}, choose $L>0$
so that $\min_{[0,S]\times[0,1]}(g_u+Lg)>0$. Put
$F_0(u)=u(1-u)\e^{-Lu}$ and $R=-u_x/F_0(u)$. Then
\begin{equation}\label{eq:ratio}
 R_t=R_{xx}-2F_0'(u)R R_x+
 R F_0(u)\big((f/F_0)_u+F_0''(u)R^2\big).
\end{equation}
The last term is nonnegative for $0\le R\le m_1$ with
$m_1$ sufficiently small. We work on short observation
intervals and then take a finite cover. Start at $s_i>0$
just before such an interval, choosing it so $X$ varies
by less than $\gamma_0/4$ up to the right endpoint. We
use Step~1 on this enlarged interval. For
$0<\eta<\min(\gamma_0/4,z_0)$ set
\[
 B(t)=T(X(t/T)+\eta),\qquad
 b(t)=B(s_iT)+(c_0/2)(t-s_iT).
\]
On $b(t)\le x\le B(t)$ the function
$m_1(1-\e^{-\gamma(x-b(t))})$ is a lower solution of
\eqref{eq:ratio} if $\gamma+2\|F_0'\|_\infty m_1<c_0/2$.
Indeed its time derivative is $-c_0/2$ times its positive
spatial derivative and its second derivative is $-\gamma$
times that derivative. The interval expands from a point
and stays within the band of Step~1. At $b(t)$ the trial
vanishes. At $B(t)$ we have $R\ge-u_x/u$, bounded below by
a positive constant independent of small fixed $\eta$ for
sufficiently large $T$ depending on $\eta$, by
Proposition~\ref{prop:rate}. Decrease $m_1$ to bound the
trial there as well. Comparison is valid also at the initial
vertex by strict positivity and continuity there.

Take $\eta$ small compared with the slow time before the
observation interval. Then $TX(t/T)-b(t)$ is bounded below
there by a positive multiple of $T$, and the half-height
differs from $TX(t/T)$ by $o(T)$. Hence $R\ge m_1/2$ for
a physical distance of order $T$ on each side of that height.
Integrating $-u_x/(u(1-u))\ge m_1\e^{-L}/2$ proves the
existence of the inverse and its lower bound on a strip
$|y|\le\delta_0 T$. Beyond the band on the right the upper
estimate of Proposition~\ref{prop:rate} at a fixed distance
less than $\min(\gamma_0,z_0)$ gives $u\le\e^{-cT}$.
Decreasing $\delta_0$ ensures that all these levels are
rightmost. The upper bound is \eqref{eq:grad}.
\end{proof}
\subsection{Boundary estimates in height}
Fix a differentiability point $s_0\in(0,S)$ and put
$c=X'(s_0)$, $a_0=a(s_0)$, $\beta=\beta_*(s_0)$.
For $a_0>0$ set $n=\nu_-(s_0,c)$. For every $\eta>0$,
on $|t/T-s_0|\le\sigma$ with $\sigma$ small enough,
\begin{equation}\label{eq:edge}
 p(t,\delta T)>n-\eta,\qquad
 p(t,\delta T)<n+\eta\quad\text{if }c>c_*(s_0)
\end{equation}
for all sufficiently small fixed $\delta>0$ and then
sufficiently large $T$. In fact
\[
 c_1\delta\le x(t,\delta T)/T-X(t/T)\le C_1\delta .
\]
The upper estimate follows from \eqref{eq:pbound} and
\eqref{eq:position}. For the lower one use \eqref{eq:Ilaw}
at slow distance $c_1\delta$ where $I\le Cc_1\delta<\delta$
for small $c_1$. Apply Proposition~\ref{prop:rate} at the inverse
points, first at fixed $\delta$, and use Lemma~\ref{lem:edge}
with $1-u\to1$ there. This proves \eqref{eq:edge}.

We also need a bound between bounded heights and this
exterior boundary. The larger root of the least wave suffices.

\begin{lemma}\label{lem:rightstrip}
Given $\eta>0$, there is $Y_0$ such that for all sufficiently
small $\sigma>0$, all sufficiently small fixed $\delta>0$
depending on $\sigma$, and then large $T$,
\begin{equation}\label{eq:rightstrip}
 p(t,y)\le\beta+\eta\qquad
 (|t/T-s_0|\le\sigma,\quad Y_0\le y\le\delta T).
\end{equation}
\end{lemma}
\begin{proof}
Set $B=\beta+\eta/3$. For $y\ge Y_0$ large enough,
$|t/T-s_0|\le2\sigma$ small enough and $P\ge B$,
\[
 g-EP^2\le-\rho P^2,\qquad P(g_u-2P^2)J\le CP\e^{-y}
\]
for some $\rho>0$, since $\beta\ge\sqrt{a_0}$. Take $Y_0$
also so large that $P_*(s_0,Y_0)<B$. By \eqref{eq:stepup}
and continuity, $p(t,Y_0)\le B$ for small $\sigma$ and large
$T$. Start at $t_i=(s_0-2\sigma)T$ and set $N=2\delta T$
within the strip of Lemma~\ref{lem:strip}. On $[Y_0,N]$ take
the upper function
\[
 B+\frac{\eta}{3}(1-\e^{-(y-Y_0)/2})
 +C_1\sqrt{1+N}
 \big(\e^{\gamma(y-Y_0-v(t-t_i))}+\e^{\gamma(y-N)}\big).
\]
At its value $P$ the operator
$\partial_t-P^2\partial_{yy}-(g-EP^2)\partial_y$
is nonnegative on both exponentials for
$0<\gamma<\rho/2$, $0<v<\rho B^2/2$.
On the increasing bounded term it gives at least
$c_2\eta P^2\e^{-(y-Y_0)/2}$, enough to absorb the reaction
in \eqref{eq:p} for large $Y_0$. Initial and boundary orders
follow from \eqref{eq:pbound} for large $C_1$. Taking
$\delta<v\sigma/2$ and restricting to $y\le N/2$ after
time $\sigma T$ proves the estimate.
\end{proof}
\subsection{Comparison with a frozen slope}
The equations for reciprocal slopes have a useful divergence
form. For a fixed smooth $Q=Q(y)>0$ put
\[
 W=\frac1p-\frac1Q,\qquad D=pQ,\qquad b=g-ED,\qquad
 S_Q=\partial_y(-Q'+EQ+g/Q).
\]
In this subsection $D$ is a diffusion coefficient in the height
variable. Since $p-Q=-DW$ and $(1/p)_t=(x_t)_y$, we have
\begin{equation}\label{eq:div}
 W_t=(DW)_{yy}+(bW)_y+S_Q .
\end{equation}
The sign of $b/D$ far to the right decides whether a boundary
estimate is needed there.

\begin{lemma}\label{lem:kato}
On a strip $[-N,N]$ suppose \eqref{eq:pbound} holds and $Q$
is bounded above and away from zero, uniformly in $N$.
Assume $b/D\ge\rho>0$ for $y<-Y_0$. On $y>Y_0$ assume either
\[
 \text{\rm(i)}\quad b/D\ge\rho,\qquad\text{or}\qquad
 \text{\rm(ii)}\quad b/D\le-\rho.
\]
Let $H=W_+$ or $(-W)_+$, requiring in (i) that $H$ vanish
near $N$ throughout the time interval.
For sufficiently large $N$ there is a positive weight $\phi$,
comparable to $\e^{\gamma y}$ in (i) and to $\e^{-\gamma|y|}$
in (ii), such that for almost every $t$
\begin{equation}\label{eq:kato}
 M'(t)\le-\kappa M(t)+
 \int_{-N}^N\phi|S_Q|\dd y+C\sqrt{1+N}\e^{-\gamma N}.
\end{equation}
For a fixed smooth nondecreasing $\chi$ equal to zero on
$(-\infty,1/4]$ and one on $[1,\infty)$, we use
\[
 M(t)=\int_{-N}^N\chi_N\phi H\dd y,\qquad
 \chi_N(y)=
 \begin{cases}
 \chi(y+N)&\text{in (i)},\\
 \chi(y+N)\chi(N-y)&\text{in (ii)} .
 \end{cases}
\]
Any sufficiently small fixed $\gamma>0$ works, with constants
$C,\kappa>0$ independent of $N$ and time.
\end{lemma}

\begin{proof}
We construct weights with $D\phi''-b\phi'\le-\kappa\phi$.
Note that $\inf D>0$ and $|b/D|$ is bounded.

\head{(i)}
Take a nonnegative compactly supported smooth $\psi$ equal to
one on $[-Y_0,Y_0]$ and let
\[
 \phi(y)=\int_{-\infty}^y
 \exp\left(\gamma l-C_0\int_{-\infty}^l\psi(v)\dd v\right)\dd l .
\]
For large $C_0$ and small $\gamma$,
$\phi''/\phi'-b/D=\gamma-C_0\psi-b/D$ is uniformly negative.
Since $\inf\phi'/\phi>0$, this gives the estimate.

\head{(ii)}
Use $\phi(y)=\exp(-\gamma\int_0^y h(v)\dd v)$ with smooth
nondecreasing $h$ equal to $-1,1$ at the two ends and to
a small positive multiple of $\sinh(Ky)$ on $[-Y_0,Y_0]$.
For $K>\sup |b/D|+1$ and small $\gamma$,
$\gamma h^2-h'+(b/D)h$ is uniformly negative on the middle
interval. Outside it the same holds by the signs of $b/D$
and $h$ and the positive lower bound on $|h|$. Multiplying
by $\gamma D\phi$ gives the estimate.

In either case $H_t\le(DH)_{yy}+(bH)_y+|S_Q|$ in distributions.
Indeed convex approximation and $D>0$ give
\[
 \1_{\{DW>0\}}(DW)_{yy}\le((DW)_+)_{yy}=(DW_+)_{yy}.
\]
The first derivatives obey the chain rule. The same applies to $-W$.
Integrating against $\chi_N\phi$ produces the error
\[
 \int_{-N}^N H\big[D(\chi_N''\phi+2\chi_N'\phi')
                      -b\chi_N'\phi\big]\dd y .
\]
In (i) there is no right endpoint term since $H$ vanishes
there on a neighborhood. The first two derivatives of
$\chi_N$ are uniformly bounded and supported on end intervals
of length one where $\phi+|\phi'|\le C\e^{-\gamma N}$.
Since $H$ is bounded and $|D|+|b|\le C\sqrt{1+|y|}$,
the error is bounded by the last term in \eqref{eq:kato}.
\end{proof}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:selection}]
We prove \eqref{eq:vel} for $t/T\to s_0$. A strict speed
perturbation permits the comparison even when the least
wave has a double spatial root.

\head{Case 1. Positive linear growth.}
Suppose $a_0>0$. Use $c'=c+\eta$ with $\eta>0$.
If $c>c_*(s_0)$, take $\eta<c-c_*(s_0)$ and use $c'=c-\eta$
as well. For each speed used put $Q=P(s_0,c',\cdot)$ and
$n'=\nu_-(s_0,c')$. We compare first at $N=\delta T$ on
$|t/T-s_0|\le\sigma$. Choose $\varepsilon>0$ such that
\[
 3\varepsilon<|n-n'|
   =|\nu_-(s_0,c)-\nu_-(s_0,c')|
\]
for every speed used. The small root decreases strictly with
speed even from a double root. By \eqref{eq:edge} with tolerance
$\varepsilon$ and $|Q(N)-n'|<\varepsilon$ from \eqref{eq:proots},
\[
 \begin{array}{ll}
 c'=c+\eta\!: & p(t,N)>n-\varepsilon>n'+\varepsilon>Q(N),\\
 c'=c-\eta\!: & p(t,N)<n+\varepsilon<n'-\varepsilon<Q(N)
                     \quad(c>c_*(s_0)).
 \end{array}
\]
Thus $W_+$ in the first comparison and $(-W)_+$ in the second
vanish near $N$ by continuity on the closed time interval.

For the drift we use the product of the roots at the least
speed. Since $c'>c_*(s_0)$ and $\beta=\nu_+(s_0,c_*(s_0))$,
\begin{equation}\label{eq:gap}
 \beta n'<\beta\,\nu_-(s_0,c_*(s_0))=a_0 .
\end{equation}
Choose $\omega>0$ with $(\beta+\omega)(n'+\omega)<a_0-2\omega$
for each comparison. By \eqref{eq:rightstrip} and
\eqref{eq:proots}, for $Y_0\le y\le N$ we can ensure
$p\le\beta+\omega$, $Q\le n'+\omega$ and $g(t/T,U)\ge a_0-\omega$.
Hence
\[
 b/D=g/(pQ)-E\ge\frac{a_0-\omega}{a_0-2\omega}-1>0.
\]
On the left use $-E\to1$. These estimates hold for fixed
large $Y_0$, small $\sigma$, small fixed $\delta$ depending
on $\sigma$, and then large $T$. In particular the drift
bounds in Lemma~\ref{lem:kato}(i) are independent of
$\sigma,\delta$ at fixed $\eta$.

Since $Q$ solves \eqref{eq:ode} with $g(s_0,U)$,
\[
 |S_Q|=\left|\partial_y\frac{g(t/T,U)-g(s_0,U)}{Q}\right|
 \le C\sigma^\zeta\min(1,\e^{-\rho_1 y})
\]
for some $\rho_1>0$ by Lemma~\ref{lem:frozen}. Choose
$\gamma<\rho_1$ in \eqref{eq:kato}. The initial integral at
$(s_0-\sigma)T$ is at most $C\e^{\gamma\delta T}$. By
observation at least $\sigma T/2$ units of time have elapsed.
Taking $\gamma\delta<\kappa\sigma/2$ and integrating
\eqref{eq:kato} yields $\limsup M(t)\le C\sigma^\zeta$.
Letting $\sigma\downarrow0$ bounds every local limit of $p$
from below by $P(s_0,c+\eta,\cdot)$ and, when available,
from above by $P(s_0,c-\eta,\cdot)$. For $c=c_*(s_0)$
the upper bound is \eqref{eq:stepup}. Let $\eta\downarrow0$.

\head{Case 2. Zero linear growth.}
If $a_0=0$, no active segment can end there by
\eqref{eq:support} and Lemma~\ref{lem:trim}. Thus $c=c_*(s_0)$.
Take $Q=P_*(s_0,\cdot)$ and apply (ii) to both signs.
Indeed $g/(pQ)$ is uniformly small far right for small $\sigma$
by the uniform positive lower bounds on $p,Q$. The weight
is now integrable, $|S_Q|\le C\sigma^\zeta$ suffices and no
right boundary order is needed. The same integration gives
the common limit $P_*(s_0,\cdot)$.

The compactness from \eqref{eq:invertbound} upgrades the
convergence of $p$ to local $C^1$ convergence in $y$.
Hence \eqref{eq:x} and \eqref{eq:ode} give $x_t\to c$
uniformly on compact height intervals. Integrating
$x_y=1/p$ from zero and inverting gives the profile limit
in $C^2_{\loc}$. Lemma~\ref{lem:strip} ensures that the
rightmost crossings vary differentiably near the observations.
Every sequence has a subsequence of the form
\eqref{eq:subcost}, and the limits just obtained are independent
of that choice. This completes \eqref{eq:vel}.
\end{proof}

\section{Departure from a continued pushed wave}\label{sec:paths}

When a pushed branch meets the linear spreading speed, the
least speed alone no longer specifies how to continue the
branch. There are waves at every speed above the minimum.
We specify the continuation by its spatial exponent and compare
its integrated speed with the variational position.

Let $b>0$ be continuous. Suppose a wave of right exponent
$b(s)$ exists at speed $c_b(s)=b(s)+a(s)/b(s)$, and
\begin{equation}\label{eq:branch}
 c_*=\begin{cases}
 c_b,&a\le b^2,\\
 2\sqrt a,&a>b^2 .
 \end{cases}
 \qquad C(s)=\int_0^s c_b(v)\dd v .
\end{equation}
By right exponent we mean the limit of $-W'/W$ at $+\infty$.
Assume the hypotheses of Theorem~\ref{thm:selection} and
$Z=X$. For $a(0)<b(0)^2$ define the
departure time on the given slow interval by
\[
 \sd=\inf\{s>0:X(s)\ne C(s)\},\qquad \inf\varnothing=\infty .
\]
At a finite departure $X(\sd)=C(\sd)$ by continuity.
When $0<\sd<S$, the velocity is continuous there if the
one-sided derivatives of $X$ agree, and jumps upwards otherwise.
On an open interval of equality, \eqref{eq:vel} gives this
branch as the limiting local wave with speed $c_b$.
The comparison of scaled positions gives no bound on the
phase in physical space.

Starting with the frozen wave at time zero gives a fixed
trace of rate $b(0)$, by integration of its logarithmic
derivative and the unit-interval bounds of Section~\ref{sec:law}.
Its scaled position tends to $W_{b(0)}$ by
Theorem~\ref{thm:selection}. Exact translation requires a
separate check. Indeed if $W(s,z)=W_{s,c_b(s)}(z)$ is
differentiable in $s$, then for
$v(t,x)=W(t/T,x-TC(t/T))$,
\[
 v_t-v_{xx}-f(t/T,v)=T^{-1}W_s(t/T,x-TC(t/T))
\]
by \eqref{eq:tw}. Unless stated otherwise we use the step
position $X=W_\infty$ in this section.

\subsection{A constant exponent and nonmonotone growth}
When $b$ is constant, the accumulated excess of growth above
$b^2$ decides whether the front still follows the branch.
It is the largest past excess that matters. Set
\[
 D_b(s)=A(s)-b^2s,\qquad M(s)=\max_{0\le v\le s}D_b(v).
\]

\begin{theorem}\label{thm:record}
Under \eqref{eq:branch} with constant $b$, for every $s>0$
in the time range,
\begin{equation}\label{eq:deficit}
 C(s)-W_\infty(s)\ge
 \frac{M(s)^2}{b(b+\sqrt{\max a})^2s},\qquad
 W_\infty(s)=C(s)\ \Longleftrightarrow\ M(s)=0.
\end{equation}
With cost $H(\ell)=b\ell$, $W_b=C$ throughout.
\end{theorem}

\begin{proof}
The loss relative to $C$ on a wave interval is the integral
of $(\sqrt a-b)_+^2/b$. On an ordinary linear segment of
length $l$ it is $l(\lambda-b)^2/b$. Define $j=(D_b')_+$
on each wave interval and $j=(\Delta D_b)_+/l$ on each linear
one. In the second case $D_b$ stays below its chord by
\eqref{eq:prefix}, and $\Delta D_b=l(\lambda^2-b^2)$. Hence
\[
 M(s)\le\int_0^s j\dd v,\qquad
 C(s)-\text{total displacement}\ \ge\
 \frac{\int_0^s j^2\dd v}{b(b+\sqrt{\max a})^2}.
\]
Cauchy--Schwarz and the supremum over partitions give the bound.

Suppose $M(s)=0$. For $\eta>0$, a positive maximum of
$C(v)-W_\infty(v)-\eta v$ on $[0,s]$ cannot occur where
$a(v)\le b^2$. Indeed the increment of $C-W_\infty$ over
$[v-l,v]$ is at most $\int_{v-l}^v(c_b-c_*)=o(l)$.
Where $a(v)>b^2$, $D_b$ increases near $v$ and
$D_b(v)\le D_b(0)$. There is a last $r<v$ with
$D_b(r)=D_b(v)$, and $D_b$ stays below this value on
$(r,v)$. The chord from $r$ to $v$ with $\lambda=b$ is
therefore admissible with zero loss. This again excludes a
positive maximum. Let $\eta\downarrow0$.

For cost $b\ell$ the initial segment has the same loss
$l(\lambda-b)^2/b$, since $b\ell=A(l)-l\lambda^2$.
Consider a positive maximum of $C(v)-W_b(v)-\eta v$.
As above, we exclude $a(v)\le b^2$ by appending a wave.
If $a(v)>b^2$ and some $r<v$ satisfies $D_b(r)=D_b(v)$,
the chord from the last such $r$ again gives zero loss.
Otherwise $D_b(w)<D_b(v)$ for every $w<v$, since $D_b$
increases near $v$. In particular $D_b(v)>D_b(0)=0$.
The initial point $\ell=D_b(v)/b$ now gives an admissible
segment with $\lambda=b$ and zero loss. This excludes a
positive maximum in every case. Letting $\eta\downarrow0$
gives $W_b=C$.
\end{proof}

For the step, suppose $M(r)=0$ and $a>b^2$ on $(r,s)$.
Then $W_\infty=C$ throughout $[r,s]$ exactly when
$\int_r^s(a-b^2)\dd v\le-D_b(r)$. Once $M$ is positive,
a later decrease of $a$ cannot restore equality, even if
the instantaneous velocity returns to the branch speed.
\subsection{Identifying a launch time}
Now suppose $a$ is strictly increasing. Every ordinary linear
segment is admissible. For $r<s$ define
\[
 \bav(r,s)=\frac{A(s)-A(r)}{s-r},\qquad
 \lambda_{r,s}=\sqrt{\bav(r,s)},\qquad
 L(r,s)=2(s-r)\lambda_{r,s},
\]
using the continuous diagonal values. Strict concavity gives
\begin{equation}\label{eq:jensen}
 L(u,r)+L(r,s)<L(u,s)\qquad (u<r<s).
\end{equation}
An interior launch therefore has a precise relation to the
frozen wave at that time.

\begin{proposition}\label{prop:pair}
For the step and strictly increasing $a$, every active
segment from $0<r<s$ satisfies
\begin{equation}\label{eq:pair}
 X'(r)=c_*(r)>2\sqrt{a(r)},\qquad
 \lambda_{r,s}=\beta_*(r).
\end{equation}
At a differentiability point $s$ its exponent is also
$\nu_-(s,X'(s))$. In particular, under \eqref{eq:branch},
on any open interval with $X=C$ and $a>b^2$,
each $s$ satisfies either $b(s)=\lambda_{0,s}$ or
$b(s)=b(r)=\lambda_{r,s}$ for an interior launch.
\end{proposition}

\begin{proof}
No linear segment is active at $r$, since otherwise
\eqref{eq:jensen} improves the arrival at $s$. Writing
$V=V_{H_\infty}$, we have
$c_*(r)\le V(r-)\le V(r)=c_*(r)$ by continuity of $c_*$
and Proposition~\ref{prop:reg}. Thus $X'(r)=c_*(r)$. Differentiate $X(v)+L(v,s)$
at its maximum $r$ using
\begin{equation}\label{eq:Lder}
 \partial_s L=\lambda_{r,s}+a(s)/\lambda_{r,s},\qquad
 \partial_r L=-\lambda_{r,s}-a(r)/\lambda_{r,s}.
\end{equation}
We obtain $c_*(r)=\lambda_{r,s}+a(r)/\lambda_{r,s}$
with $\lambda_{r,s}>\sqrt{a(r)}$. This proves \eqref{eq:pair}.
The exponent at arrival follows from Proposition~\ref{prop:reg}.
On the stated interval $X'=c_b>c_*$, so there is such a
linear arrival, possibly from zero, with exponent $b(s)$.
\end{proof}
\subsection{A single frozen transition}
Suppose \eqref{eq:branch} holds with $a$ strictly increasing,
$a,b$ of class $C^1$ at positive times, and
$a<b^2$ before $\sfz\in(0,S)$, $a>b^2$ afterwards.
Define
\begin{equation}\label{eq:G}
 G(r,s)=b(r)^2-\bav(r,s),\qquad
 R(s)=a(s)^2-b(s)^2\bav(0,s).
\end{equation}
For $0<r<\min(s,\sfz)$,
\[
 \partial_r(C(r)+L(r,s))=
 (b(r)-\lambda_{r,s})\left(1-\frac{a(r)}{b(r)\lambda_{r,s}}\right).
\]
Its sign is that of $G$. The next two cases describe a
maximizing launch that moves continuously and a jump to
a disturbance from time zero.

\begin{proposition}\label{prop:signs}
Under these assumptions, for the step the following tests
hold, with the signs of $G_r$ imposed on
$0<r<\min(s,\sfz)$ for all $0<s\le S$.
\begin{enumerate}
\item If $G_r<0$, then $X=C$ up to $\sfz$. For $s>\sfz$,
\begin{equation}\label{eq:single}
 X(s)=C(r)+L(r,s),\qquad X'(s)=\lambda_{r,s}+a(s)/\lambda_{r,s},
\end{equation}
where $r=0$ if $G(0,s)\le0$, and otherwise $r$ is the unique
zero of $G(\cdot,s)$ in $(0,\sfz)$.
\item If $G_r>0$ and $R$ has a single zero in $(0,\sfz)$
with $R<0$ before and $R>0$ after it in this interval, then
$\sd$ is the unique solution of $C(s)=L(0,s)$ in $(0,\sfz)$.
We have $X=C$ up to $\sd$ and $X(s)=L(0,s)$ thereafter.
There is an upward corner at $\sd$.
\end{enumerate}
At $s=S$ the derivative in \eqref{eq:single} is from the left.
\end{proposition}

\begin{proof}
\textbf{(1)} For $s\le\sfz$ we have $G(s,s)\ge0$, so
$C(r)+L(r,s)\le C(s)$ for $0\le r\le s$. By induction
no partition improves on $C$, and waves attain it.
Now let $s>\sfz$. In a finite partition split any wave
interval containing $\sfz$ in its interior at $\sfz$.
Leave a linear interval crossing $\sfz$ intact. Let $r$ be
the last partition point at or before $\sfz$. The sum up to
$r$ is at most $C(r)$. Every wave interval after $r$ lies
entirely in $[\sfz,s]$, so its displacement is at most the
linear one by concavity of the square root and \eqref{eq:branch}.
By \eqref{eq:jensen} the sum from $r$ onwards is at most
$L(r,s)$, including any crossing chord. Conversely waves up
to $r$ and one chord thereafter attain $C(r)+L(r,s)$ for
each $r\in[0,\sfz]$. Hence
\begin{equation}\label{eq:postmax}
 X(s)=\max_{0\le r\le\sfz}\{C(r)+L(r,s)\}.
\end{equation}
Since $G(\sfz,s)<0$ and $G$ decreases in $r$, the derivative
test gives the asserted unique maximizer. It depends
continuously on $s$ by compactness.
Bounding the difference of two maxima by the differences at
their respective optimizers gives the derivative by \eqref{eq:Lder}.

\head{(2)}
For $s\le\sfz$ the maximum of $C(r)+L(r,s)$ over
$0\le r\le s$ is at an endpoint since $G$ is increasing in $r$.
At $s=\sfz$ the unique maximizer is zero since
$G(\sfz,\sfz)=0$ and $G_r>0$. The derivative of
$L(0,s)-C(s)$ has the sign of $R$ for $s\le\sfz$, as
$\lambda_{0,s}<\sqrt{a(s)}\le b(s)$. The difference therefore
crosses zero exactly once in $(0,\sfz)$ with positive derivative.

The proposed position is attainable. It dominates every appended
wave increment, since its derivative is at least $c_*$
away from the corner, using $\partial_s L(0,s)>2\sqrt{a(s)}$
after $\sfz$. For a linear increment starting on $L(0,r)$
use \eqref{eq:jensen}. For a start on $C(r)$ use the endpoint
maximum when $s\le\sfz$, and $G(r,s)<0$ for $r\le\sfz$
when $s>\sfz$ by strict increase of the average with $s$.
Induction gives the upper bound for all partitions.
\end{proof}

To apply Proposition~\ref{prop:signs}, consider the cubic in
\cite[Sec.~IV.2, (26)]{TMvK},
\begin{equation}\label{eq:power}
 g(s,u)=a(s)+(1+a(s))u,\qquad
 a(s)=s^\alpha,\qquad b(s)^2=(1+a(s))/2,\quad\alpha>0 .
\end{equation}
Here $\sfz=1$ and \eqref{eq:branch} follows from the
$h=0$ calculation at the start of Appendix~\ref{sec:noncubic},
which allows all ratios $a/b^2$. For $0<r<\min(s,1)$,
\[
 G_r(r,s)=\int_0^1(1-v)
        \big[a'(r)-a'(r+v(s-r))\big]\dd v .
\]
For $0<\alpha<1$ we have $G_r>0$ and
$R=a((2\alpha+1)a-1)/(2(\alpha+1))$. Thus departure
precedes $1$ by Proposition~\ref{prop:signs}(2).

For $\alpha>1$ we have $G_r<0$. By
Proposition~\ref{prop:signs}(1) and
$G(0,s)=1/2-s^\alpha/(1+\alpha)$ the launch is interior
precisely on
\[
 1<s<s_e:=((1+\alpha)/2)^{1/\alpha}.
\]
Here $G_s<0$, so the maximizing $r$ decreases from $1$ to
zero. We have $\lambda_{r,s}=b(r)<b(s)<\sqrt{a(s)}$.
Since $\lambda+a(s)/\lambda$ decreases on $(0,\sqrt{a(s)})$,
\eqref{eq:single} gives $X'>c_b$. Thus $X>C$ by integration
and $X>L(0,s)$ by uniqueness in \eqref{eq:postmax}.
As $s\downarrow1$, $r\to1$ and $\lambda_{r,s}\to1$.
Thus the velocity is continuous at departure, with both
one-sided speeds equal to $2$. At $s_e$ and thereafter
the launch is from zero.

For $\alpha=1$ we have $G=(1-s)/2$ independently of $r$.
For $s\le1$ the function $C(r)+L(r,s)$ is nondecreasing
in $r$, so induction over the partition again gives $X=C$.
Every $0\le r\le1$ gives $C(r)+L(r,1)=C(1)$. For $s>1$
the merger in the proof of \eqref{eq:postmax} still applies,
and the objective is strictly decreasing in $r$. Hence
$X(s)=L(0,s)$ there. The left and right speeds at $1$ are
$2$ and $3/\sqrt2$.
These departure times concern the scaled step position.
A crossing of a specified velocity fraction is a different
observable.

For comparison, start \eqref{eq:power} with its pushed wave
$U(qx)$ at $s=0$, where $q=1/\sqrt2$. The frozen profile
$U(b(s)x)$ now depends on $s$. Even agreement of the scaled
position with $C$ fails at large $s$. Indeed $A(s)/s$ tends
to infinity, so by \eqref{eq:Gkbest} and the formula for
nondecreasing $a$ before \eqref{eq:kc},
\[
 W_q(s)\ge qs+\frac{s^{1+\alpha}}{q(1+\alpha)},
 \qquad C(s)=O(s^{1+\alpha/2})
 \qquad(s\to\infty).
\]
\subsection{Early, immediate and delayed departure in noncubic equations}
We now keep the growth and the frozen transition time fixed.
Consider the reactions
\begin{equation}\label{eq:implicit}
 g(s,u)=a(s)+2B(s)^2u+h(s,u),\qquad h(s,0)=h_u(s,0)=0.
\end{equation}
For $h=0$ the wave with $B=b$ has constant slope $P=b$.
To continue this branch for small $h$, we determine $B$ and
the wave together by requiring $P-b=O(U)$ at the right end.
This condition specifies the rate of approach to the limiting
slope and also selects a wave at the double root. The exact
neighborhood and uniqueness statement are in
Proposition~\ref{prop:implicit}.

For $0\le s\le1$ take
\begin{equation}\label{eq:kpaths}
 a=\tfrac14+s,\quad b^2=\tfrac{13}{20}+\kappa(s-\tfrac25),
 \qquad h(s,u)=0.015(1+s)u^2\cos u .
\end{equation}
For $\kappa=0.8,0.25,0$ we have $a<2b^2$ and
$0.015(1+s)<b^2/20$, as can be checked at both endpoints.
Since $|\cos u-u\sin u|\le1$ on $[0,1]$,
Proposition~\ref{prop:implicit} constructs a smooth $B(s)$
for each path satisfying \eqref{eq:branch}. In particular
all three reactions have the same frozen crossing $\sfz=0.4$.
\begin{corollary}\label{cor:three}
For the step in \eqref{eq:implicit}--\eqref{eq:kpaths}, the
departure times for $\kappa=0.8,0.25,0$ are respectively
the unique positive root of $C(s)=L(0,s)$ in $(0,0.4)$,
$0.4$ and $0.8$. The first departure has a velocity jump.
The other two have continuous velocity, with $X'>c_b$
just after the second departure and $X'<c_b$ just after
the third.
\end{corollary}

\begin{proof}
Here $G_r=\kappa-1/2$. At $\kappa=0.8$, $R$ is a quadratic
with positive leading coefficient, negative at zero and
positive at $0.4$. Proposition~\ref{prop:signs}(2) applies.
For the two other paths the optimizer of
Proposition~\ref{prop:signs}(1) after $\sfz$ is
\[
 r=\max\big(0,\sfz-(s-\sfz)/(1-2\kappa)\big).
\]
Its limit at $\sfz$ is $\sfz$, so the speed there is continuous.
For $\kappa=0.25$ and $0.4<s<0.6$ we have
$\lambda_{r,s}=b(r)<b(s)<\sqrt{a(s)}$. This gives the strict
positive speed difference. For $\kappa=0$,
$D_b(s)=s(s-0.8)/2$. Theorem~\ref{thm:record} gives equality
up to $0.8$ and strict separation thereafter. At $0.8$ the
start reaches zero continuously. For larger $s$,
$b<\lambda_{0,s}<\sqrt{a(s)}$, giving the negative difference.
\end{proof}

For the first two examples allow small $C^1$ changes of $a,b$
and small changes of $h$ in $C^1([0,1];C^2[0,1])$ within
\eqref{eq:implicit}, recomputing $B$ by
Proposition~\ref{prop:implicit}. Relative to the new frozen
crossing, the first still has $\sd<\sfz$ and the second
$\sd=\sfz$. Indeed $a-b^2$ has a transverse zero, the
parameter bounds are strict and $G_r$ stays uniformly away
from zero, since $\bav_r=\int_0^1(1-v)a'(r+v(s-r))\dd v$.
In the first case the zero of $R$ is simple and its endpoint
signs persist. In the second $b'$ stays strictly positive,
so just after the crossing the interior launch again gives
$\lambda_{r,s}<b(s)<\sqrt{a(s)}$.
For equality $X=C$ to persist on an open interval with $a>b^2$,
Proposition~\ref{prop:pair} requires at each $s$ there either
$b(s)=\lambda_{0,s}$ or $b(s)=b(r)=\lambda_{r,s}$ for some
$0<r<s$.

Figure~\ref{fig:paths} compares the formulas with the motion
at a finite ramp duration. For the early case the root is
approximately $0.203645$. We give the computation and a mesh
comparison in Appendix~\ref{sec:examples}.

\begin{figure}
 \centering
 \includegraphics[width=\linewidth]{figures/branches.pdf}
 \caption{Limiting speeds relative to $c_b$ in \eqref{eq:kpaths}
 (curves) and corresponding half-height estimates at
 $T=6400$ (sample markers).}
 \label{fig:paths}
\end{figure}

\section{Which Nagumo fronts follow the continued wave?}\label{sec:nag}

For the ramp of \cite[Sec.~6, (6.3)]{AGGHS} the exponent
is constant. Both the departure time and the initial points
capable of changing it can be computed explicitly. Set
\begin{equation}\label{eq:nag}
 g(s,u)=s+u,\quad q=1/\sqrt2,\quad
 C(s)=qs+s^2/(2q),\quad \lambda_0(s)=\sqrt{s/2}.
\end{equation}
By the $h=0$ calculation in Appendix~\ref{sec:noncubic},
$b=q$ and $\sfz=1/2$. The normalized profile here is independent
of $s$. For the initial pushed wave $U(qx)$ the solution is
\begin{equation}\label{eq:exactN}
 u(t,x)=U\big(q(x-TC(t/T))\big).
\end{equation}
Indeed $U'=-U(1-U)$ and $qC'=q^2+s$ with $2q^2=1$.
For a related solution with time-dependent coefficients in
the KPP range see \cite[Example~2, (2.18)]{NR}.
Here we ask when general data give the same scaled position.

\subsection{Exponential mass and an additional initial cost}
A finite positive cost at arbitrarily small slow distances to
the right can postpone the effect of an exponential tail.
We include it in the comparison.

\begin{theorem}\label{thm:exp}
For \eqref{eq:nag}, the step position is
\begin{equation}\label{eq:stepnag}
 W_\infty(s)=
 \begin{cases}
 C(s),&s\le1,\\
 2s\lambda_0(s),&s\ge1 .
 \end{cases}
\end{equation}
For $H(\ell)=B+k\ell$ on $\ell>0$ with $B\ge0$, $k>0$,
the position agrees with $W_\infty$ up to $d_{B,k}$ and
with $E_{B,k}(s)=ks+(s^2/2-B)/k$ thereafter.
The time $d_{B,k}$ is specified by
\begin{equation}\label{eq:earlyB}
 (q-k)s\left(\frac{s}{2q}-k\right)=B,\quad
 s\in[2qk,1]\qquad\text{if } k<q,\ B\le(q-k)^2 ,
\end{equation}
and in all other cases by
\begin{equation}\label{eq:lateB}
 s(\lambda_0(s)-k)^2=B,\qquad
 s\ge\max(1,2k^2).
\end{equation}
Each equation has a unique root in the indicated range.
For $k=q$, $B=0$ we have $d_{0,q}=1$ but the position is
$C$ for all $s$, so $\sd=\infty$.
\end{theorem}
\begin{proof}
Since $D_q(s)=s(s-1)/2$, Theorem~\ref{thm:record} gives
the first piece of \eqref{eq:stepnag}. For $s>1$ use
Proposition~\ref{prop:signs}(1) with $G(r,s)=(1-r-s)/2$,
so the optimizer is zero.

The need for mixed partitions is already visible at $s=3/4$.
The wave alone loses speed relative to $c_b$ after $1/2$,
and $C(s)-L(0,s)=qs(1-\sqrt{s})^2>0$ there. Yet the wave
up to $r=1/4$ followed by the chord with
$\lambda^2=(r+s)/2=q^2$ gives
$C(r)+2q(s-r)=C(s)$.

For initial points $\ell>0$ the growth is convex after
integration and every affordable chord is admissible.
The quantity to maximize at time $s$ is
\[
 \ell+2\sqrt{s(s^2/2-B-k\ell)},\qquad 0<k\ell\le s^2/2-B .
\]
If $s^2/2-B\le k^2s$, the value is at most $L(0,s)$
whenever the set is nonempty. Otherwise the maximizer is
$\ell=(s^2/2-B)/k-ks$ and the value is $E_{B,k}$. The
differences $k(E_{B,k}-C)$ and $k(E_{B,k}-L(0,s))$
are the left sides of \eqref{eq:earlyB} and \eqref{eq:lateB},
respectively, minus $B$.

For $s\le1$ a positive optimizer requires $k<q$. For this
range of $k$, the expression in \eqref{eq:earlyB} is
negative on $(0,2qk)$ and increases from zero to $(q-k)^2$
on $[2qk,1]$. At a root there,
$s^2/2-B-k^2s=ks(C(s)/s-2k)>0$. For $s\ge1$, a positive
optimizer requires $s>2k^2$. On the interval in
\eqref{eq:lateB} its left side increases strictly to infinity
from $(q-k)^2$ for $k<q$ and from zero otherwise. At the
root, $s^2/2-B-k^2s=2ks(\lambda_0(s)-k)\ge0$.
Once positive, the optimizer stays positive since its
derivative $s/k-k$ is then positive.
It remains to check concatenations. The proposed position
dominates every appended wave displacement. Indeed, after
an early root with $s\le1/2$ we have
$E'_{B,k}=k+s/k\ge q+s/q$ up to $1/2$, and for $s\ge1/2$
we have $k+s/k\ge2\sqrt s$. For an ordinary chord from
$r$ to $s$ starting on $W_\infty$, Definition~\ref{def:X}
gives $W_\infty(r)+L(r,s)\le W_\infty(s)$. If the value
at $r$ comes from a paid chord, set $h=B+k\ell$ for its
maximizing start. Cauchy--Schwarz gives
\[
 \ell+2\sqrt{r(A(r)-h)}+L(r,s)
 \le\ell+2\sqrt{s(A(s)-h)} .
\]
The merged chord is admissible by convexity of $A$ and
$h\ge0$. Thus every partition is bounded by the
proposed position, which is itself approached by the step
or attained by the initial optimizer.
\end{proof}

For a concrete comparison let $B>0$ and take $T$ so large
that $2\sqrt T<T^2$ and $B/T<k$. Let $L_T$ be the linear
interpolant through
\[
 (\sqrt T,0),\qquad(2\sqrt T,BT),\qquad
 (T^2,BT),\qquad(2T^2,0),
\]
extended by zero outside this interval. The traces
\[
 \min(1,\e^{-kx-L_T(x)})\quad\text{and}\quad
 \min(1,\e^{-kx})
\]
agree on each fixed compact set for large $T$ and have
identical ultimate tails for each $T$. Both are nonincreasing.
For each fixed $\ell>0$, $L_T(T\ell)=L_T(T\ell+1)=BT$
eventually, so the unit-interval bounds give limiting costs
$B+k\ell$ and $k\ell$. At $k=q$ only the latter position
agrees with $C$ for all $s$. The same conclusions hold for
$U(qx+L_T(x))$ and $U(qx)$, since
$\tfrac12\min(1,\e^{-y})\le U(y)\le\min(1,\e^{-y})$.
Thus even exact agreement with the initial wave on every
fixed compact interval for large $T$ and on $x\ge2T^2$
leaves the cost at $x=T\ell$ undetermined.

\subsection{A necessary and sufficient condition for persistence}
For fixed traces, \eqref{eq:stepnag} gives an infinite threshold
in \eqref{eq:kc}. Thus even tails that influence the motion
only very late can be detected by observing all positive
slow times.

\begin{corollary}\label{cor:fixed}
Let $u_0$ be any fixed measurable trace in $[0,1]$ with
positive mass on a bounded interval. For \eqref{eq:nag},
finite limits of $\Xt(sT)/T$ at all $s>0$ for one fixed
height exist if and only if
\begin{equation}\label{eq:tailrate}
 k=\lim_{x\to\infty}-\frac1x\log\int_x^\infty u_0(v)\dd v
 \ \in(0,\infty].
\end{equation}
The limit is $W_k$ at every height. At each positive
differentiability point of $W_k$, \eqref{eq:vel} gives the
physical velocity and the centered profile.
The departure time from $C$ is
\begin{equation}\label{eq:departure}
 \sd=\begin{cases}
 2qk,&0<k<q,\\
 \infty,&k=q,\\
 1,&q<k\le\infty .
 \end{cases}
\end{equation}
For families satisfying \eqref{eq:seedmass} with regular
$\Hm,\Hp$, convergence of the scaled positions to $C(s)$
at every $s>0$ for one height is equivalent to
$H_T(\ell)\to q\ell$ for every $\ell>0$.
In this case, along $t/T\to s>0$ the level velocities
converge to $q+s/q$ and the half-height centered profile to
$U(q\,\cdot\,)$ in $C^2_{\loc}$.
\end{corollary}

\begin{proof}
For $s\ge1$, \eqref{eq:stepnag} gives
$W_\infty(s)^2=4sA(s)$. The whole quotient in \eqref{eq:kc}
is therefore $W_\infty(s)/(2s)=\sqrt{s/2}$.
Thus $k_c=\infty$ and Theorem~\ref{thm:fixedgeneral}
requires a single positive rate, possibly infinite.
With the convention $-\log\infty=-\infty$, put
$M(x)=\int_x^\infty u_0(v)\dd v$. We have
\[
 \M(x)\le M(x)\le \sum_{j\ge0}\M(x+j).
\]
A positive limiting rate of $\M$ gives the same rate for
$M$ by exponential comparison. Conversely an infinite rate
for $M$ suffices immediately. For a finite positive rate of
$M$ and any $\gamma>0$,
\[
 (1+\gamma x)\M(x)\ge M(x)-M((1+\gamma)x)
                         =(1-o(1))M(x).
\]
This proves equivalence. Theorem~\ref{thm:exp} with $B=0$
gives \eqref{eq:departure}.

For a family converging to $C$ we have $X=Z=C$ by
Theorem~\ref{thm:selection}. At $s>1$, $C'=q+s/q>2\sqrt s$.
Thus for each of $\Hm,\Hp$ there is an active segment with
exponent $q$ by Proposition~\ref{prop:reg}. An ordinary one
would require $(s+r)/2=q^2$, which is impossible. The required
initial point is $\ell=C(s)-2qs=s(s-1)/(2q)$ and its cost
is $s^2/2-sq^2=q\ell$. As $s$ runs from $1$ to infinity
these points cover $(0,\infty)$. The converse follows from
Theorems~\ref{thm:selection} and~\ref{thm:record}. Since $C$
is differentiable, \eqref{eq:vel} applies at every $s>0$
in any window with $S>s$. The frozen profile at $C'(s)$ is
$U(q\,\cdot\,)$ by \eqref{eq:tw} and uniqueness.
\end{proof}

For the step, one can now specify the order of limits for
the spatial decay discussed in Section~\ref{sec:intro}.
At fixed $s>0$, by \eqref{eq:vel}, \eqref{eq:stepnag} and
\eqref{eq:proots},
\[
 \lim_{z\to\infty}\lim_{T\to\infty}
 \frac{-u_x}{u}\big(sT,X_{1/2}^T(sT)+z\big)=
 \begin{cases}q,&s\le1,\\ \sqrt{s/2},&s>1.\end{cases}
\]
For $s>1$ the smaller root corresponds to the speed
$3\sqrt{s/2}>2\sqrt s$. At fixed $T$, however, the Gaussian
upper bound $u(t,\cdot)\le\e^{(s+1)t}G_t*u_0$ for $0<t\le sT$
gives $-x^{-1}\log u(sT,x)\to\infty$ as $x\to\infty$.
By integration, the logarithmic derivative at fixed $T$
cannot have a finite limit at infinity.

For $k<q$ the speed jump at $2qk$ is
$E'_{0,k}(2qk)-C'(2qk)=q-k$. It occurs before the frozen
transition exactly when $k<q/2$, and at the transition for
$k=q/2$. For $q<k<\infty$ there are two continuous changes.
The speed after $1$ is $3\sqrt{s/2}$ until $s=2k^2$, then
$k+s/k$. For $k=\infty$ the speed $3\sqrt{s/2}$ persists after $1$.

The conclusion at $k=q$ allows an unbounded phase even for
fixed data. Put $m(y)=2+\tfrac12(y+\sqrt{1+y^2})$ and
$F=\log m$. Consider
\[
 v(t,x)=U\big(q(x-TC(t/T))-F(x-2qt)\big).
\]
Use $u_0=v(0,\cdot)$, which has rate $q$ since
$m(x)\sim x$ as $x\to+\infty$. With $y=x-2qt$ one obtains
\[
 \frac{v_t-v_{xx}-v(1-v)(s+v)}{v(1-v)}
 =-\frac{m''(y)}{m(y)}+2vF'(y)(F'(y)-2q)\le0
\]
by convexity of $m$ and $0\le F'\le1/2$. Hence $u\ge v$.
For fixed $s>1$ and any fixed $L$, $v(sT,TC(s)+L)\to1$
because $C(s)>2qs$. Thus $\Xt(sT)-TC(s)\to+\infty$
although this difference is $o(T)$ and \eqref{eq:vel} holds.

\appendix
\section{A noncubic branch specified by its tail}\label{sec:noncubic}

We justify the construction used in Corollary~\ref{cor:three}.
The unknown coefficient $B$ in \eqref{eq:implicit} allows
us to prescribe how the slope approaches its limit at zero
amplitude. We suppress the time variable and treat $a,b,h$
as parameters. For $h=0$ one has $P=b$ at $B=b$ by
\eqref{eq:ode}. When $b>\sqrt a$ this is the larger spatial
root and hence the least wave by \eqref{eq:proots}. When
$b\le\sqrt a$ the constant $\sqrt a$ is an upper function
at speed $2\sqrt a$, proving \eqref{eq:branch} for this cubic
without restriction on $a/b^2$.

For a nonzero perturbation the following estimates include
the double root. The derivative of $h(u)/u$ is understood by
continuity at zero.

\begin{proposition}\label{prop:implicit}
Suppose $b>0$, $0\le a/b^2<2$ and $h\in C^2[0,1]$ satisfies
$h(0)=h'(0)=0$ and
\begin{equation}\label{eq:hsmall}
 \|(h(u)/u)'\|_\infty\le b^2/20 .
\end{equation}
For $g=a+2B^2u+h(u)$ there is a unique pair $B>0$, $P$ solving
\eqref{eq:ode} subject to
\begin{equation}\label{eq:rapid}
 c=b+a/b,\qquad P=b(1+Uw),\qquad
 \max(\|w\|_\infty,|2B^2/b^2-2|)\le3/100 .
\end{equation}
The pair depends smoothly on the parameters, $\partial_b B>0$
at fixed $a,h$, and \eqref{eq:branch} holds. The wave
in \eqref{eq:rapid} has tail $K\e^{-bx}(1+o(1))$ for some
$K>0$. For $a>b^2$ the least wave instead has tail
$K_* x\e^{-\sqrt a\,x}(1+o(1))$, $K_*>0$.
\end{proposition}
\begin{proof}
We solve a linear equation with one free constant and use
its inverse in a contraction. We then vary $b$ to determine
the least speed and its tail.

\head{Step 1. A bounded inverse.}
Write $u=U(y)$, $\eta=a/b^2$, $\gamma=2-\eta\in(0,2]$.
For a bounded continuous $F$ on $\R$ consider
\begin{equation}\label{eq:shootode}
 w'=(\gamma-5u)w+\sigma+F(y),\qquad \sigma\in\R .
\end{equation}
Let $\mu=u^\gamma(1-u)^{5-\gamma}$, and denote the mean
against $\mu(y)\dd y$ by angle brackets. Since
$\mu'=(5u-\gamma)\mu$ and $\mu$ decays exponentially at
both ends, the only bounded solution is
\begin{equation}\label{eq:betaop}
 \sigma=-\langle F\rangle,\qquad
 w(y)=\mu(y)^{-1}\int_{-\infty}^y
            \mu(v)(F(v)-\langle F\rangle)\dd v .
\end{equation}
This is bounded, using the complementary integral at the
right end. In particular $\langle u\rangle=\gamma/5$.
If $F$ as a function of $u$ has Lipschitz constant $L$,
then $\|w\|_\infty\le L/5$. Indeed multiplying the numerator
by $\int\mu$ gives
\[
 \int_{v\le y<z}\mu(v)\mu(z)(F(v)-F(z))\dd v\dd z .
\]
The absolute difference is bounded by $L(U(v)-U(z))$,
and for $F=u$ the solution is $w=1/5$.

A second bound avoids derivatives. If $|F|\le Lu$, then
$\|w\|_\infty\le2L$. To verify it let
$M_-=\int_{-\infty}^y\mu$, $M_+=\int_y^\infty\mu$.
Integrating $5u\mu=\mu'+\gamma\mu$ from either side gives
\[
 |w(y)|\le\frac L5
 \min\left(1+2\gamma M_-/\mu,\ -1+2\gamma M_+/\mu\right).
\]
Under $v=U(z)$ the density becomes
$v^{\gamma-1}(1-v)^{4-\gamma}\dd v$ with reversed orientation.
For $u\le\gamma/5$ bound the second factor by one on $[0,u]$
to get
$\gamma M_+/\mu\le(1-\gamma/5)^{\gamma-5}\le(5/3)^3$.
For $u\ge\gamma/5$ bound the first factor on $[u,1]$
by $\max(1,u^{\gamma-1})$ to get
\[
 \gamma M_-/\mu\le
 \frac{\gamma}{5-\gamma}(5/\gamma)^{\max(1,\gamma)}
 \le25/6 .
\]
The upper bounds as functions of $\gamma$ increase up to $2$,
as follows by logarithmic differentiation on either side of $1$.
This proves the second bound.

\head{Step 2. The nonlinear problem.}
Set $H_0(u)=h(u)/(b^2u)$, $\sigma=2B^2/b^2-2$.
Substituting \eqref{eq:rapid} into \eqref{eq:ode} gives the
equation \eqref{eq:shootode} with
\begin{equation}\label{eq:betaerror}
 F=H_0(u)+R,\qquad
 R=\frac{uw}{1+uw}\big((\eta+2u)w-\sigma-H_0(u)\big).
\end{equation}
On the closed ball of radius $m=3/100$ in the maximum norm
for $(w,\sigma)\in C_b(\R)\times\R$, with $C_b$ the space of
bounded continuous functions, we have $|R|\le ru$,
where
\[
 r=\frac{m(5m+1/20)}{1-m}<0.0062.
\]
Since $H_0(0)=0$ and $\Lip H_0\le1/20$, the pair obtained
from \eqref{eq:betaop} has norm at most
$\max(1/100+2r,\,2(1/20+r)/5)<m$.
By the quotient rule the Lipschitz constant of $R/u$ with
respect to the pair is at most $(10m+1/20+r)/(1-m)$.
Applying the second bound in Step~1, the map has Lipschitz
constant less than $0.74$. Thus a unique fixed point exists.
It gives $B>0$, $P>0$ and $g\ge a+1.92b^2u$. Since
$P-b=O(\e^{-y})$ on the right, integration of $1/P$ gives
the asserted exponential tail.
\head{Step 3. Dependence on the exponent.}
The operator $(w,\sigma)\mapsto w'-(\gamma-5u)w-\sigma$
from $C_b^1(\R)\times\R$ to $C_b(\R)$ is affine in $\gamma$
and has bounded inverse by \eqref{eq:betaop}, locally for
$0<\gamma<5$. Thus the inverse depends smoothly on $\gamma$.
Smooth dependence of the fixed point follows by the implicit
function theorem, since the derivative of the contraction
has norm less than one. At boundary parameter values this
means restriction of a smooth local extension.

At fixed $a,h$ write $L=E-g/P^2$. Differentiation gives
\[
 (\partial_y-L)(P_b-1)=L-1+\eta+4B B_b U/P .
\]
Multiply by $\exp(-\int_0^y L)$ and integrate on the line.
The boundary terms vanish since $L$ is strictly negative
far left, $L(+\infty)=1-\eta>-1$ and $P_b-1=O(U)$ on
the right. Also
\[
 1-\eta-L=2U+g/P^2-\eta
 \ge 2U+\frac{\eta+1.92U}{(1+mU)^2}-\eta>0.
\]
Hence $B_b>0$. In particular one may locally prescribe $B$
and solve for $b$.

\head{Step 4. The least wave.}
For $b>\sqrt a$, \eqref{eq:proots} implies minimality of
the wave with the larger root. For $b=\sqrt a$ its speed is
the linear lower bound. If $b<\sqrt a$, increase $b$ to
$\sqrt a$ at fixed $a,h$. The assumptions remain valid and
$B$ increases by Step~3. The slope at the larger $B$ is
an upper function at speed $2\sqrt a$ for the smaller
reaction. Lemma~\ref{lem:frozen} and its construction give
\eqref{eq:branch}.

In this last case put $\lambda=\sqrt a$. Both waves we now
compare have speed $2\lambda$. Let $P$ be the slope of the
least-speed wave at the original, smaller $B$, and let
$P_0=\lambda+O(\e^{-y})$ be the slope of the critical wave
constructed at the larger $B$. With $g$ at the smaller $B$
and $\delta_1>0$ the increase in $2B^2$, \eqref{eq:ode} gives
\[
 D=P_0-P,\qquad
 D'=(E-g/(P_0P))D+\delta_1 U/P_0.
\]
By \eqref{eq:proots}, $D(-\infty)>0$. A first zero would
have $D'>0$, so $D>0$ throughout. Both slopes tend to
$\lambda$. Hence
$D\ge c_\alpha\e^{-\alpha y}$ far right for every $\alpha>0$,
as the coefficient of $D$ tends to zero. Expanding gives
$D'=-D^2/\lambda+O(D^3+\e^{-y})$. First $(1/D)'\to1/\lambda$
by the exponential lower bound. Substituting $D\sim\lambda/y$
back gives $1/D=y/\lambda+O(\log y)$ and
$D=\lambda/y+O(y^{-2}\log y)$. Integration of $1/P$ yields
$x=(y+\log y)/\lambda+\mathrm{const}+o(1)$ and proves the
claimed tail.
\end{proof}

\section{Finite ramp durations in the noncubic example}\label{sec:examples}

Figure~\ref{fig:paths} compares $V_{H_\infty}(s)-c_b(s)$
with numerical estimates of $(X^T_{1/2})'(sT)-c_b(s)$ for
the step in \eqref{eq:implicit}--\eqref{eq:kpaths}.
Each limiting curve
follows the zero line until departure. The open and filled
circles at the early departure give the left and right limits
of the macroscopic velocity difference. At this corner
\eqref{eq:vel} gives no instantaneous limit. The vertical
dotted line marks $\sfz$. For the limiting curves we use
Corollary~\ref{cor:three} at $s=i/500$, $1\le i\le500$,
and at $\sd$. At $s=0$ we use their common right limit, zero.
The strict parameter bounds before
Corollary~\ref{cor:three} persist slightly beyond $s=1$,
so we can use \eqref{eq:vel} at $1$ by extending the paths.

For each finite $T$ we sample at $s=0.05,0.06,\ldots,1$.
The figure shows every eighth sample at $T=6400$, starting
at $0.06,0.08,0.10$ for $\kappa=0.8,0.25,0$, respectively
(blue diamonds, orange squares, green triangles). The ordinate
is $100$ times each difference. Table~\ref{tab:gaps} gives
the unscaled terminal differences and the sensitivity to a
joint refinement. The finite-duration results have no
certified error bounds.

\begin{table}
 \caption{Terminal speed minus $c_b(1)$ in \eqref{eq:kpaths}
 and maximum absolute speed change under joint refinement.}
 \label{tab:gaps}
 \centering
 \begin{tabular}{rrrr}
 \toprule
 $\kappa$ & $T=6400$ & Limit & Change at $T=1600$\\
 \midrule
 $0.8$  & $0.07057$  & $0.07049$  & $1.50\cdot10^{-6}$\\
 $0.25$ & $0.01723$  & $0.01743$  & $3.65\cdot10^{-7}$\\
 $0$    & $-0.04793$ & $-0.04726$ & $1.59\cdot10^{-7}$\\
 \bottomrule
 \end{tabular}
\end{table}

For $\kappa=0.8$, put $b_0=b(0)$ and
$\phi(z)=(1+1/\kappa)z/3+1/4-b_0^2/\kappa$. Integration gives
\[
 C(s)=\frac{2}{\kappa}
    \big[b(s)\phi(b(s)^2)-b_0\phi(b_0^2)\big].
\]
Writing $\mathcal D(s)=10^{23}(C(s)-2s\sqrt{1/4+s/2})$, we obtain
\[
 \begin{aligned}
 \mathcal D(0.2036450648513)&\in[71140741,71140742],\\
 \mathcal D(0.2036450648515)&\in[-123525875,-123525874].
 \end{aligned}
\]
For these bounds enclose each square root between consecutive
multiples of $10^{-40}$ by squaring.
By Corollary~\ref{cor:three}, this brackets the limiting
$\sd$ independently of the numerical evolution.

\head{Shooting and interpolation.}
For each $\kappa$ we compute $B$ at $s_i=i/128$,
$0\le i\le128$. We integrate \eqref{eq:shootode} with
\eqref{eq:betaerror} from $y=-36,36$ to zero, together with
its derivative in $\sigma$. In the notation of
Appendix~\ref{sec:noncubic} put
\[
 D_L=\sqrt{(1+\eta)^2+4(\eta+2+\sigma+H_0(1))}.
\]
At $y=-36$ and $36$ we initialize $(w,\partial_\sigma w)$
with the respective limiting values
\[
 \left(\frac{D_L-1-\eta}{2}-1,\frac1{D_L}\right),\qquad
 \left(-\frac{\sigma}{2-\eta},-\frac1{2-\eta}\right).
\]
Indeed $w(-\infty)=P(-\infty)/b-1$ by \eqref{eq:rapid}
and \eqref{eq:proots}. On the right $F=O(U)$, so boundedness
in \eqref{eq:shootode} gives $w(+\infty)=-\sigma/(2-\eta)$.

For clarity, writing $p_0=1+uw$, $u=U(y)$ and
$g_0=\eta+u(2+\sigma+H_0(u))$, the two equations used are
\[
 w'=(2-3u-g_0/p_0)w+\sigma+H_0(u),\qquad
 (\partial_\sigma w)'=(2-3u-g_0/p_0^2)\partial_\sigma w+1/p_0.
\]
Starting at $\sigma=0$ we apply Newton's method to
$w_L(0)-w_R(0)$, where the subscripts indicate integration
from the left and the right. We update each of the 129
components separately and integrate them together by DOP853 with
relative and absolute tolerances $2\cdot10^{-12}$ and
$2\cdot10^{-13}$. We stop when the largest absolute mismatch
is below $4\cdot10^{-13}$, allowing ten evaluations.
Write $B_i=b(s_i)\sqrt{1+\sigma_i/2}$ for the resulting
values. The cubic spline $B_{65}$ through the even indices
uses not-a-knot conditions at both ends. For each path
\[
 \max_{0\le i\le128}|B_{65}(s_i)-B_i|<3\cdot10^{-8}.
\]
This comparison includes the 64 intervening midpoints.

\head{Time integration.}
We evolve $\e^{jz}u(t,F(t)+z)$ in double precision with
$j=1/\sqrt2$, $F(t)=TC(t/T)$ and $T=400,1600,6400$.
Let $S_l(t)$ denote the following split step on $[t,t+l]$.
The two reaction steps, each of duration $d=l/2$, use
the same coefficients evaluated at $s=(t+l/2)/T$. In the
nonlinear region we apply classical fourth-order Runge--Kutta
to the physical value $u$ with these frozen coefficients,
adding
\[
 \left(\e^{ad}-\sum_{i=0}^4(ad)^i/i!\right)u(1-u)
\]
to the update to preserve linear amplification at zero.
Farther right we only multiply by $\e^{ad}$.

Between the two reaction steps the heat update at $z$ is
a weighted sum of the tilted values at $z+y$. For
$\Delta F=F(t+l)-F(t)$ the weights are proportional to
$G_l(y-\Delta F+2jl)$, with sum $\e^{j^2l-j\Delta F}$.
We take $y=i\Delta z$ for
$|i|\le\lceil(11\sqrt{2l}+5l)/\Delta z\rceil$.
Exterior physical values are one on the left and zero on
the right. When $t=0$ the step trace is unchanged by reaction.
For this first diffusion we use the exact physical value
$\tfrac12\operatorname{erfc}((z+\Delta F)/(2\sqrt l))$
in the nonlinear region and set the field to zero beyond it.
The advance through $l=\Delta t$ is
\[
 \tfrac13\big(4 S_{l/2}(t+l/2)\circ S_{l/2}(t)-S_l(t)\big).
\]
Thus the two shorter steps have their own midpoints.

The main mesh uses $B_{65}$ and spacings
$(\Delta z,\Delta t)=(0.125,0.08)$. Starting at zero we
round the left and right extents $72+0.008T$ and
$0.26T+9\sqrt{2T}$ outwards to mesh points. The nonlinear
region consists of nodes $z<70+0.05T$. At $T=1600$ we
also take $(0.0875,0.04)$, multiply both extents and the
cutoff by $1.28$ before discretizing, and use a not-a-knot
spline through all 129 shooting values.

\head{Measurement.}
In the nonlinear region, take the rightmost node with
$u\ge1/2$. Use the polynomial through nine physical values
centered at that node to locate the crossing in the next
cell. In cell units we accept an endpoint with residual
below $2\cdot10^{-13}$ in absolute value and otherwise use
Brent's method with absolute tolerance $10^{-13}$. With
spatial derivatives of this polynomial and coefficients
at the observation time, the velocity estimate is
$-(u_{xx}+f(s,1/2))/u_x$. We require $u_x<-10^{-7}$.
The last column of
Table~\ref{tab:gaps} gives the maximum absolute difference
of the two estimates at the 96 paired times for $T=1600$.
All refinement parameters change together.

\pagebreak[4]\section*{Use of AI}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature,
preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based
on the arguments presented in the paper. The author takes responsibility for the manuscript.

\end{document}